\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\U}{\mathbb U}
\newcommand{\PP}{\mathbb P}
\newcommand{\A}{\mathbb A}
\newcommand{\cO}{\mathcal O}
\newcommand{\cS}{\mathcal S}
\newcommand{\cX}{\mathcal X}

\newcommand{\NS}{\operatorname{NS}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\CH}{\mathrm{CH}}
\newcommand{\Hdg}{\mathrm{Hdg}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\Km}{\operatorname{Km}}
\title{Hodge and Tate for products of K3 surfaces\\from two families of period curves}
\author{Christopher D. Long}
\date{31 December 2026}
\hypersetup{pdftitle={Hodge and Tate for products of K3 surfaces from two families of period curves},pdfauthor={Christopher D. Long}}
\begin{document}
\maketitle
\begin{abstract}
We prove the rational Hodge conjecture for every finite product of complex K3 surfaces on two families of ternary period curves over $\Q(\sqrt2)$. We also prove rational Tate over finitely generated fields of characteristic zero. The factors may have different parameters and different cup forms, and their Picard numbers may jump. The dense sets of the earlier construction do not give this conclusion. We identify the two ambient trace forms with previously studied rank-eight quadratic spaces and give a common proof of the ordinary Hodge assertion on both loci, using the geometry of OpenAI, lelong\_ridge and Pineda Montoya--Men{\dj}u\v si\'c. A square identity on an open period domain gives an exterior trace and the prescribed Kuga--Satake tensor, allowing a kernel in the initial operators. We use rational equations on weight-one spaces to compare different members, including pairs with no Hodge similarity. For families with special orthogonal monodromy, we construct two relative cubic classes and locally a smooth threefold generating both together with divisor and point classes, even at Picard jumps. We obtain fixed bundles through all infinitesimal orders, bounds for a common field of cycle classes and an extension to products with Kuga--Satake factors. For good reductions of number-field models we prove a separate mixed-product Tate theorem, including crystalline classes, for a common real quadratic field acting in relative dimension two or three.
\end{abstract}

\section{The period curves}\label{start}

A countable dense set on a curve can be a union of isolated algebraicity loci. Thus the dense sets in \cite[Theorem~1]{long} do not by themselves give a single cycle at the generic point. We solve this problem for the curves of that theorem by going back to their ambient forms. The argument uses an open set of periods in six dimensions before imposing the equations of a period curve.

For a product of different surfaces, algebraic cycles on their individual powers may miss a Hodge class that identifies two transcendental spaces. Even if those spaces are isomorphic as Hodge structures, no rational Hodge similarity need exist. Our main product result, Theorem~\ref{product}, includes such pairs. We recover the identification by a trace calculation on the associated abelian varieties. Corollary~\ref{siblings} gives this phenomenon for every matched pair of Picard number $16$ on the two curves below.

Let $s=\sqrt2$, $E=\Q(s)$, $u=s-1$, $e=2+s$. The distinguished real embedding $\sigma$ sends $s$ to the positive square root. Put
\begin{equation}\label{pair}
 \Phi_+=\langle 3u,u,-1,-1\rangle_E,\qquad \Phi_-=e\Phi_+ .
\end{equation}
Choose any line of norm $-a$ in $\Phi_+$ with $a$ totally positive. Write $W(a)$ for its orthogonal complement. The corresponding complement in $\Phi_-$ is $eW(a)$. In fact every such $a$ is possible. The five-dimensional form $\Phi_+\perp\langle a\rangle$ is isotropic at every finite place by dimension and at both real places by signature. Apply Hasse--Minkowski, noting that $\Phi_+$ itself is definite at the second embedding. Witt cancellation gives uniqueness up to isometry \cite[Corollary~1.42 and Theorems~5.31, 6.1]{sp}.

For either ternary space $W$ put $q_W=\Tr_{E/\Q}(\ ,\ )_W$ on the underlying six-dimensional rational space. Fix any isometric embedding in the rational K3 lattice $\Lambda_\Q$, where $\Lambda=\U^3\perp E_8(-1)^2$ and $\U$ denotes a hyperbolic plane. The periods are the oriented positive planes in $W_{\sigma,\R}$. We include every smooth projective K3 realization, with any extra rational classes perpendicular to the plane. In families one can take a primitive positive polarization perpendicular to $W$ and a compatible level on the polarized open. The group on $W$ is $\operatorname{Res}_{E/\Q}\SO(W)$. This is the period-curve convention of \cite[\S1]{long}.

Use rational Betti cohomology unless indicated otherwise. For a smooth projective complex K3 surface $S$ write $T(S)=\NS(S)_\Q^\perp\subset H^2(S)$, with its actual cup form. Rational Hodge means algebraicity of every rational class of type $(r,r)$, with rational coefficients. For a model over $K\subset\C$, rational Tate means that for all primes $\ell$ and all $r$ the cycle map
\[
 \CH^r(S_K^n)\otimes\Q_\ell\longrightarrow
 H^{2r}_{\text{\rmfamily\'et}}(S_{\bar K}^n,\Q_\ell(r))^{\operatorname{Gal}(\bar K/K)}
\]
is surjective. We use $\CH$ with rational coefficients.

\begin{theorem}\label{curves}
For every $a$ as above, on every period component for $W(a)$ or $eW(a)$, every surface satisfies rational Hodge on all its powers. Rational Tate holds on all powers for every model over a finitely generated subfield of $\C$ and over every finite extension of that field.

Let $\cS\to C$ be a smooth projective K3 family over a connected smooth algebraic complex curve whose periods are as above, carrying the rational subvariation $W$ with monodromy in $\SO(W)(E)$. There are two classes in $\CH^3(\cS\times_C\cS\times_C\cS)$ whose restrictions at every fibre give a rational basis of the subspace with complexification
\begin{equation}\label{cubic}
   \bigwedge\nolimits^3 W_\sigma\ \oplus\
   \bigwedge\nolimits^3 W_{\sigma'}\ \subset W_\C^{\otimes3}.
\end{equation}
Here $\sigma'$ is the other embedding and the two summands use the complex eigenspaces. At a jump the assertion is about the fixed rank-six system $W$.
\end{theorem}

Examples are the perpendiculars to $\langle-3(3+\sqrt2)\rangle$ and $\langle-(3-\sqrt2)\rangle$, together with both partners. The theorem includes the entire prime-indexed series of \cite[Theorem~1 and Proposition~13]{long}. The two local square tests detect low Witt index of the trace forms. Neither is required here. Theorem~\ref{product} below allows arbitrary products of different members. Corollaries~\ref{siblings} and~\ref{generators} give a correspondence on the paired curves and a finite list of generators, respectively. Section~\ref{fields} determines the Galois action needed for descent, including a bound on the constant extension for the two relative cycles in Corollary~\ref{constant}. Corollary~\ref{more} enlarges the set of curves using a local test. Theorem~\ref{bundle} gives a fixed representative through every infinitesimal order and a smooth threefold in the cube whose class suffices with divisor and point classes. Theorem~\ref{ksmixed} allows Kuga--Satake factors. For good reductions Theorem~\ref{finite} in Section~\ref{reduction} gives a separate mixed-product result.

\subsection{Two larger loci and priority}

Write $I_j=\langle1\rangle^j$ and work over $\Q$ in
\begin{equation}\label{ambient}
 V_2=\U^2\perp(-I_4),\qquad
 V_3=\U^2\perp\langle-1,-1,-3,-3\rangle
      \simeq \U^2\perp A_2(-1)^2 .
\end{equation}
For the last equality diagonalize each $A_2(-1)$ as $\langle-2,-6\rangle$ and use sums and differences in the equal pairs.

\begin{theorem}\label{big}
Let $S$ be a smooth projective complex K3 surface. If $T(S)$ embeds isometrically over $\Q$ in $V_2$ or $V_3$, the all-powers Hodge and Tate assertions of Theorem~\ref{curves} hold for $S$.
\end{theorem}

The Hodge statements on these two loci have substantial antecedents. OpenAI \cite[Theorem~1.2]{oa} states a stronger result for $V_2$, there denoted $V_P$. For $V_3$, lelong\_ridge \cite[Theorems~A and B]{ridge} gives the order-six construction and states the conclusion conditional on inputs from \cite{oa}. Pineda Montoya and Men{\dj}u\v si\'c \cite[\S\S11--12, 15]{pm} give a further proof for $V_2$, including a relative cylinder argument and an exterior trace. For the $V_2$ embedding test in rank six see also \cite[\S4]{census}. The ambient forms for the dihedral pair already appear in \cite[Theorem~4(a)--(b)]{pairref}. The geometric occurrence and ordered-pair calculations of \cite{long} address a different question. Its construction at a dense set is unnecessary for Theorem~\ref{curves}.

We give the ordinary Hodge argument for both spaces without assuming the conclusions of those preprints. For the short reduction to those statements see Lemma~\ref{traceforms} and the deduction immediately following it. Sections~\ref{seed}--\ref{compare} rework their geometric proofs. Section~\ref{dom} gives curves over a common period chart. Section~\ref{pencils} constructs the auxiliary K3 surface over the function field of the original pencil, so that the two quadratic changes of parameter in Section~\ref{compare} apply to this same surface. The automatic Clifford relation for a curve correspondence when the endomorphism field is $\Q$ appears in \cite[Proposition~5.2]{auto}. Section~\ref{exterior} obtains the needed relation by testing the square on a moving line. This uses the full six-dimensional chart before restricting to a curve. Section~\ref{mixed} recovers the prescribed Kuga--Satake tensor in Proposition~\ref{exact} and descends intertwiners through rational equations to pass to products. We make no claim of priority for either quadratic locus. We do not address the generalized Hodge conjecture.

\begin{lemma}\label{traceforms}
The trace forms of $\Phi_+$ and $\Phi_-$ are $V_3$ and $V_2$, respectively.
\end{lemma}
\begin{proof}
For $d=r+ts$ the trace matrix of a line of norm $d$ in the basis $1,s$ is
$\left(\begin{smallmatrix}2r&4t\\4t&4r\end{smallmatrix}\right)$.
Since $eu=s$, the first two lines for $\Phi_-$ give hyperbolic planes. Each of the last two gives $\langle-4,-4\rangle$ after diagonalization. For $\Phi_+$ one gets
\[
  \langle -6,12,-2,4,-2,-4,-2,-4\rangle .
\]
Remove a $4,-4$ pair and replace two $-2$ entries by $-1,-1$. In the remaining $\langle-6,12,-2,-4\rangle$, the vector $(1,1,1,1)$ is null. The plane it spans with the first coordinate vector is hyperbolic. Its perpendicular consists of $(0,x,6x-2y,y)$ of square $-12(x^2+(y-2x)^2)$, giving $\langle-3,-3\rangle$.
\end{proof}

\begin{proof}[Deduction of Theorem~\ref{curves} from Theorem~\ref{big}]
At any of the indicated periods $W^\perp\subset\Lambda_\Q$ is rational of type $(1,1)$ and so consists of divisor classes by Lefschetz. Consequently
\[
  T(S)\ \subseteq\ (W,q_W)\ \subset\ V_i,\qquad
  i=3\ \text{for }W(a),\quad i=2\ \text{for }eW(a).
\]
The second inclusion uses Lemma~\ref{traceforms}. Both arrows are isometries onto their images. This proves the pointwise assertion, even when the first inclusion is strict. No extension of the real multiplication to a prescribed endomorphism field at a special point is needed.

The two lines in \eqref{cubic} are conjugate over $E$ and together descend to a rational plane. The Hodge multiplicities in the three types $(2,0),(1,1),(0,2)$ are $(1,1,1)$ and $(0,3,0)$, respectively. Thus the plane consists of Hodge classes. The determinant condition makes it constant, so choose two rational flat generators. For each generator parameterize finite lists of three-dimensional subschemes in the triple product with signed integral multiplicities and a positive common denominator. The relative Hilbert schemes give countably many projective parameter spaces over $C$. Equality of the weighted class with the generator is constant on connected components, as detailed in Lemma~\ref{hilbert}. The successful components cover $C$ by the pointwise assertion. One dominates, since the other images would be countably many points. A closed point on its generic fibre gives a finite multisection after normalization and closure. Pull back the universal cycles, take the proper pushforward and divide by the multisection degree and the denominator. The restrictions give the required flat class on an open and hence everywhere by compatibility of restriction with cycle classes. This works separately for both generators. In particular the degrees of the two effective parts can be bounded along each fixed family with a fixed projective embedding, by using the same flat Hilbert families. No effective bound is obtained.
\end{proof}

\section{From a moving period to exterior classes}\label{exterior}

We first give the part of the argument that uses the full period image. For a rational quadratic space $V$ of signature $(2,n)$, $n\ge1$, denote its symmetric form by $q$ and write $q(x)=q(x,x)$. A point of
\[
  \mathcal D(V)=\{[x]\in\PP(V_\C):q(x)=0,\ q(x,\bar x)>0\}
\]
defines a weight-two Hodge structure with $(2,0)$-line $\C x$. Its real $(1,1)$-space is negative definite. We use $V(1)$ for the weight-zero twist.

\begin{lemma}\label{square}
On a simply connected ball mapping to an open set of $\mathcal D(V)$, suppose there are two smooth projective curve families with weight-one systems $H_i$ and a flat, injective, rational Hodge map
\[
 V\longrightarrow H_1\otimes H_2 .
\]
Here the marking identifies the underlying local system of $V$ with a fixed rational space. Write $F:V(1)\to\Hom(H_1,H_2)$ using the alternating cup form on $H_1$. On $H=H_1\oplus H_2$ put
\[
 D(x)=
 \begin{pmatrix}0&F(x)^\dagger\\ F(x)&0\end{pmatrix},
\]
with the adjoint for the alternating forms. There is a flat rational operator $B$ such that
\begin{equation}\label{sq}
 D(x)^2=q(x)B,\qquad [B,D(y)]=0,\qquad
                 \Tr(B^k)\ne0\quad (k\ge1).
\end{equation}
For $D_k$ the alternating product of $k$ letters divided by $k!$,
\begin{equation}\label{word}
 \Tr(D_k(v)D_k(w))
   =(-1)^{k(k-1)/2}\Tr(B^k)(\textstyle\bigwedge^k q)(v,w)
 \qquad(v,w\in\textstyle\bigwedge^k V).
\end{equation}
The exterior pairing is the determinant pairing.
\end{lemma}
\begin{proof}
Taking the adjoint is a morphism of weight-zero Hodge structures, by the two polarizations. For $x$ in the moving $(2,0)$-line, $D(x)$ has type $(1,-1)$ on $H$. Its square is zero because $H$ has just two adjacent types. In flat coordinates every entry of $D(x)^2$ is a fixed homogeneous quadratic polynomial. It vanishes on an analytic open of the smooth irreducible period quadric, hence is a multiple of its defining polynomial. This proves the first identity over $\Q$. Commutation follows for each $y$ with $q(y)\ne0$ by evaluating there and then for all $y$ by linearity.

At one period take a nonzero real $(1,1)$ vector $z$. The real map $D(z)$ commutes with the Weil operator and is self-adjoint for the alternating polarization, hence is self-adjoint for the positive Hodge metric. It is nonzero by injectivity. Thus $B=D(z)^2/q(z)$ has only real nonpositive eigenvalues and at least one negative eigenvalue. This also shows that $B$ has Hodge type $(0,0)$ at every period, by making the choice anew.

For a $q$-orthogonal basis, distinct letters anticommute by polarization of \eqref{sq}. On an increasing basis wedge $D_k$ is the ordered product. Equal index sets give \eqref{word} by pairing the letters. If the sets differ, one letter occurs just once. Taking it cyclically around the trace past the other $2k-1$ letters changes the sign. This argument also applies with a nonzero kernel of $B$.
\end{proof}

\begin{proposition}\label{return}
At a point of Lemma~\ref{square}, suppose $V$ is an isometric Hodge summand in $H^2(S)$ of a projective K3 surface, contains $H^{2,0}(S)$ after complexification, and the displayed map on $V$, extended by zero on $V^\perp$, is induced by a rational cycle on $S\times C_1\times C_2$. Then every rational Hodge class in $\bigwedge^k V$ is algebraic on $S^k$. Rational Hodge holds on all powers of $S$.
\end{proposition}
\begin{proof}
We explain the contraction, following the trace method of \cite[\S15.4 and Corollary~15.2]{pm}. Projection onto $V$ is algebraic. Remove from the diagonal the point and unit terms and the inverse intersection tensor of a basis of divisors for $V^\perp$. On each curve remove the point and unit terms to select $H^1$. The pairing on $V$ and its inverse are realized by intersection and the projected diagonal. On the curves the alternating pairing and its inverse likewise use cup product and the degree-one diagonal. In particular adjoints, composition and trace of the displayed matrices use only dualities on curves, permutations and contractions. With the source projections understood, $D_k$ is therefore an algebraic tensor. All sign conventions here use the ordinary linear maps on the ordered K\"unneth factors, inserting the Koszul sign when interchanging two odd factors.

Let $v$ be rational of type $(k,k)$ in $\bigwedge^k V$. The operator $D_k(v)$ is a rational Hodge endomorphism of $H$, since we twist each input by $(1)$. Each matrix entry is thus a rational class of type $(1,1)$ in the product of the corresponding curves and is algebraic by Lefschetz. This step uses only the Hodge type of $v$. Pair this endomorphism with the tensor $D_k$ by trace. The resulting functional on the exterior power is algebraic, and \eqref{word} identifies its dual with a nonzero rational multiple of $v$. Explicitly the inverse determinant pairing is obtained by applying the tensor inverse of $q$ in the $k$ slots, then alternating, with the factorial adjustment for the normalized alternation. These operations are algebraic. This proves the exterior assertion.

We have $T=T(S)\subseteq V$. By Zarhin's theorem \cite{zarhin}, see also \cite[Chapter~3, Theorems~3.7 and~3.9]{huy}, $L=\End_{\Hdg}(T)$ is CM or totally real. The CM assertion on powers is \cite[Corollary~2.3]{va}. In the totally real case put $m=\dim_L T$. The exceptional classes are the rational subspace of $\bigwedge^m T$ whose complexification is the sum of $\bigwedge^m T_\nu$ over the embeddings of $L$. They are algebraic by the first assertion. Over $\C$ each individual volume therefore lies in the complex span of algebraic classes. Contract two copies in $m-1$ slots using cup products. In a basis orthogonal for the nondegenerate form on $T_\nu$ the cofactor formula gives a nonzero multiple of its inverse pairing in the two remaining slots. The eigenspaces are orthogonal by self-adjointness. These inverse pairings span the degree-two Hodge tensors over $\C$ by the identification of the rational space with $L$ via $q$. By \cite[Theorem~2.16]{va} these and the exceptional classes generate all Hodge tensors on $T$. Descent to rational coefficients follows by extending the rational subspace of cycle classes and testing membership. The other K\"unneth factors are generated by points, units and divisors.
\end{proof}

\subsection{Keeping the correspondence through special periods}

For the analytic assertion below see OpenAI \cite[Lemma~8.2]{oa}. We include the proof with an argument by resolution for the constancy of fibre classes.

\begin{lemma}\label{hilbert}
For a smooth proper holomorphic family of pure relative dimension with a closed relative embedding in projective space over a complex ball and a fixed rational flat class of degree $2r$, the locus where that class is algebraic is a countable union of closed analytic subsets. The same argument for a smooth projective family over a smooth algebraic curve with a global flat class gives a countable union of closed algebraic subsets. In either setting one may test the action of the cycle through fixed maps of local systems, including restriction to an open with locally constant direct images, provided the equality being tested is flat.
\end{lemma}
\begin{proof}
Use finite lists of subschemes of codimension $r$ with rational coefficients and given Hilbert polynomials. Their parameter spaces are proper over the base by the projective Hilbert scheme theorem \cite[Theorem~3.2]{hilbert}. Analytically pull back the projective flag Hilbert schemes under the holomorphic classifying map of the embedded family. Here is a direct check of holomorphicity. The Hilbert polynomial $P$ is locally constant by Riemann--Roch and smooth local triviality. For sufficiently large $d$ the kernel of restriction of degree-$d$ forms gives the Grassmannian coordinates of the ambient fibre \cite[Proposition~3.8]{hilbert}. At a fixed fibre one can compute this kernel by evaluating at $P(d)$ suitably chosen points. Indeed point evaluations span the dual of the restriction space by reducedness. Extend the points to local holomorphic sections. The evaluation matrix retains full rank nearby, so its kernel still gives the required coordinates. The map factors through the Hilbert locus since it does so on points and the ball is reduced. The lists cover all rational cycle expressions, and the discrete data are countable.

We justify flatness of the fibre classes, including at singular parameters. Work first on the algebraic flag scheme over the open Hilbert locus of smooth ambient varieties. Resolve each reduced irreducible component and pull back the universal flat subschemes. On each resolution the fundamental class in the smooth ambient family restricts to the top-dimensional fundamental class of each fibre. Indeed local parameters form a regular sequence on a flat family, so intersection with a fibre gives its fibre multiplicities \cite[\S\S6.2, 19.2]{fulton}. Restriction of a global class gives a flat section. These sections agree over any common point downstairs because the subschemes there coincide. They descend as continuous sections since the finite disjoint union of resolutions maps properly and surjectively onto the reduced flag scheme, hence is a quotient map. A continuous section in local system coordinates with discrete fibres is locally constant. Pull back now to the analytic parameter spaces. For a projective family over an algebraic curve the same reasoning applies locally, or directly by resolving the relative Hilbert components.

Equality with a prescribed flat section is constant on each connected component. There are countably many components by second countability and local finiteness in the analytic case. Their proper images are closed analytic by Remmert's theorem, or closed algebraic over an algebraic curve.
\end{proof}

We will construct for $V=V_i$ a smooth algebraic family of surfaces $X$ over a six-dimensional base. It has an algebraic projection to a summand $U_X\subset H^2(X)$ marked locally by $V$, with cup form $2q$. Its period map is locally open. The following proposition specifies exactly what is required beyond these facts. Say that a set on a ball \emph{avoids countable exclusions} if for each countable collection of proper closed analytic subsets it contains a point outside their union.

\begin{proposition}\label{transport}
Assume that on a period ball for this family there is a smooth pair of projective curve families and a dominant generically finite morphism $C_1\times C_2\to X$ on each fibre, varying algebraically or holomorphically. Suppose that on every subball the following holds on a set avoiding countable exclusions. There is a projective K3 surface $S^0$ with an isometric Hodge embedding $V\to H^2(S^0)$ and a correspondence to $X$ inducing the marked identification $V\to U_X$. Then Theorem~\ref{big} holds for this $V$.
\end{proposition}
\begin{proof}
The period map can be taken to identify the ball with an open set in $\mathcal D(V)$. Pull back from $X$ and project to $H^1(C_1)\otimes H^1(C_2)$. This flat map is injective on $V$. Indeed at a point off the countably many rational hyperplanes $V$ has no rational $(1,1)$-class. The two outer K\"unneth terms on the product of curves are Tate, so their projections vanish there by polarizability. Full pullback is injective by the degree formula. Flatness now gives injectivity everywhere.

Choose a rational embedding $V\hookrightarrow\Lambda_\Q$. One can use the two copies of $\U$ and the usual rational coordinates of $E_8(-1)$ for $V_2$, and two copies of $A_2(-1)$ inside $E_8(-1)$ for $V_3$. In the complement, of signature $(1,13)$, choose a primitive integral positive $h$ off all the root mirrors in that complement. Indeed locally only finitely many integral vectors of square $-2$ can be perpendicular to a positive vector there, by negative definiteness on the orthogonal spaces and compactness. At a period off the rational hyperplanes in $V$ the Picard space is precisely $V^\perp$. Surjectivity of the K3 period map, the chamber theorem and local Torelli give a marked smooth polarized K3 family $S(p)$ on a smaller ball with exactly the prescribed period, with $h$ ample \cite[Chapter~6, Proposition~2.8, \S2.4 and Theorem~3.1, and Chapter~8, Corollary~2.9]{huy}. A sufficiently high multiple gives a relative embedding locally.

Consider the flat map from $H^2(S(p))$ to $H^2(X(p))$ obtained by orthogonal projection to $V$ followed by the given identification. By duality it gives a flat class of degree four on the product. At a successful point the isometry of the two copies of $V$ extends by Witt's theorem \cite[Theorem~1.41]{sp} to the two full rational K3 lattices. This is a Hodge isometry, since it preserves the holomorphic line. It is algebraic by Buskin \cite[Theorem~1.1]{buskin}. Composing with the source projection and the assumed correspondence gives the prescribed class. Here and below the algebraic source K\"unneth projector cuts out degree two. In a degree-four class on a product of surfaces this also leaves just the degree-two target component. Lemma~\ref{hilbert} and countable avoidance imply that one successful image fills the ball. In particular the class is algebraic on every fibre, on the whole marked summand including extra divisors. Applying Lemma~\ref{square} and Proposition~\ref{return} proves Hodge on all powers throughout this ball.

Now embed the given $T(S)$ in $V$. Its period can be moved inside the ball by an element of $O(V)(\Q)$. Indeed the real orthogonal group acts transitively, and by Cartan--Dieudonn\'e every real isometry is a product of reflections in nonisotropic vectors, approximable by rational ones. At the new period the moved $T(S)$ is the entire transcendental space of $S(p)$. The perpendicular of the moved space is rational of type $(1,1)$, while the moved space itself has no nonzero rational $(1,1)$ vector. Extend the isometry once more by Witt. Buskin in both directions and external products transfer algebraicity of all Hodge tensors, since the remaining cohomology consists of the degree-zero and degree-four terms.

Finally the K3 Mumford--Tate theorem identifies the connected $\ell$-adic group on $H^2(1)$ with the scalar extension of the Mumford--Tate group. For the finitely generated field formulation one may project \cite[Theorem~1.1]{commelin} onto the K3 summand, taking any abelian surface over $K$. Both groups project onto the groups of that summand, and taking connected algebraic images commutes with passage to the identity component. All twisted even degrees of powers are sums of tensor powers of $H^2(1)$ and trivial factors. Thus a Galois invariant is a $\Q_\ell$-linear combination of comparison images of rational Hodge classes. A cycle on the complex power can be replaced in cohomology by one over $\bar K$. Take a $\bar K$-point of the same geometric component of the Hilbert scheme of the constant variety. Such a point exists since the Hilbert scheme is of finite type for fixed polynomial and geometric components over an algebraically closed field persist under algebraically closed extension. The fibre class agrees by flatness. The finitely many cycles used are defined over a common finite extension. Averaging by proper pushforward divided by its degree recovers the invariant over $K$. The argument applies after every finite extension.
\end{proof}

\section{Double covers with an open period image}\label{seed}

We treat the construction of \cite[\S3]{oa} and its order-six variant \cite[\S\S1--2]{ridge} in the same notation. Let $m=2$ or $3$. Take an indecomposable principally polarized abelian surface $B$, a symmetric theta bundle $M$, a line bundle $\chi\in\operatorname{Pic}^0(B)$ of exact order $2m$, and a general $[d]\in\PP H^0(B,M^2)$. The base has dimension $3+3$. Level, theta and torsion choices can be made on a finite cover. We may use a smooth irreducible algebraic chart and choose an actual representative $d$ by a local normalization. The linear system $|M^2|$ gives the quartic Kummer model, with inversion acting by a scalar on sections \cite{bl}. The divisor $D=(d=0)$ is smooth, symmetric and misses $B[2]$.

Let $\widetilde B\to B$ be the connected cyclic isogeny defined by $\chi$ and write $g$ for a generator of its kernel, acting by translation. Pull the cover $w^2=d$ defined by $M$ back to $\widetilde B$ and denote its sheet involution by $\delta$. Take the quotient by $\delta g^m$. The resulting surface $X$ is a double cover of $B'=\widetilde B/\langle g^m\rangle$, with $\pi:B'\to B$ of degree $m$. It has equation $z^2=\pi^*d$ in $L=\pi^*(M\chi)$, with the trivialization of $\pi^*\chi^2$ supplied by the cyclic construction. Indeed the sign character on $\langle g^m\rangle$ gives this twist. Inversion lifts to an involution $j$ using the symmetric structure on $M$. It commutes with $\delta$, conjugates $g$ to $g^{-1}$ and can be changed to $\delta j$. On $X$ we have $g^m=\delta$. The idempotent
\[
 P=\frac{(1+j)(1-\delta)}4
    \begin{cases}
       1 & (m=2),\\[2pt]
       1-(1+g^2+g^4)/3 & (m=3)
    \end{cases}
\]
is a product of commuting group-algebra projectors. Its image $U_X$ in degree two is the $j$-fixed part for the two primitive characters. It kills all other degrees. Indeed ample vanishing applied to $\cO_{B'}\oplus L^{-1}$ gives $H^1(X)=H^1(B')$, and the sheet acts trivially here, dually in degree three, and in degrees zero and four.

\begin{lemma}\label{latt}
There is a varying even lattice $N$ of signature $(2,14)$ with elementary $2$-group discriminant and a summand $U\subset N_\Q$ isometric to $V_m$. Pullback followed by blowdown identifies $U$ with $U_X$, multiplying pairings by two. Thus $U_X$ with half the cup pairing is isometric to $V_m$. The $(2,0)$-line of $N$ lies in $U$. With $B,M,\chi$ fixed, monodromy acts trivially on the discriminant of $N$.
\end{lemma}
\begin{proof}
The odd holomorphic two-forms are the sections of $L$ times an invariant two-form divided by $z$. Their $m$ character lines come from $H^0(B,M\chi^i)$ for odd $i$ modulo $2m$. The two primitive ones are exchanged by $j$. For $m=3$ choose the sign of $j$ so that it acts by $-1$ on the remaining line $i=3$. Thus $U_X$ has a single holomorphic line. The trace of $j$ on $H^0(L)$ is $0$ or $-1$, respectively. Holomorphic Lefschetz, with denominator $4$ and vanishing higher cohomology, gives $b=8$ or $6$ positive fibre signs over the sixteen points of $B'[2]$.

Form the double cover $Y$ of $K=\Km(B')$ obtained from $X/j$. At a positive sign the two points above the fixed point give quotient nodes, each resolved by a $(-2)$-curve. At a negative sign the points are exchanged, giving one smooth quotient point which is blown up. Equivalently blow up $X$ at all points above $B'[2]$ and take the quotient by the lifted $j$. On the base blowup, inversion fixes the exceptional line. For a positive sign its two lifts remain distinct after quotient, for a negative sign the resulting line maps isomorphically and is ramified for $Y\to K$. Thus the branch on $K$ consists of $16-b$ exceptional lines and $\pi^{-1}D/\{\pm1\}$. The latter has genus $2m+1$ by adjunction and the free involution. The curve $\pi^{-1}D$ is connected by ampleness. Consequently
\[
  \chi_{\rm top}(Y)=48+4m-2(16-b)=40,\qquad
  h^{1,0}(Y)=0,\qquad h^{2,0}(Y)=2 .
\]
The Hodge numbers follow also by taking $j$-invariants upstairs. The invariant part for $\delta$ is the pullback from $K$ and has signature $(3,19)$. The anti-invariant lattice $N$ in the torsion-free quotient of $H^2(Y,\Z)$ therefore has signature $(2,14)$ by the index theorem. It is even, since the canonical class is invariant and characteristic. The ambient lattice is unimodular. The two eigensublattices are primitive and the quotient by their sum is killed by two, so unimodular gluing identifies their discriminant groups with this elementary group. The invariant sublattice contains the K3 lattice scaled by $2$ with finite index, hence its absolute determinant is a square. This also holds for $N$. The invariant space is fixed pointwise when $K$ is fixed, which proves the discriminant assertion.

Each positive sign contributes the difference of the two exceptional curves, of square $-4$. These differences are mutually orthogonal. Their orthogonal complement in $N_\Q$ pulls back precisely to $H^2(X)^{j=+,\delta=-}$ with pairing multiplied by two. This follows from the blowup decomposition, since at negative signs the exceptional class downstairs is sheet-invariant. All these identifications are flat. At every odd prime $N$ is unimodular and diagonalizable with unit entries, so its Hasse invariant there is $1$. Determinant, signature, reciprocity and local classification \cite{sp} give
\[
    N_\Q\simeq\U^2\perp(-I_{12}).
\]
Removing the $b$ differences gives $V_2$ for $m=2$ and $\U^2\perp(-I_6)$ for $m=3$.

In the latter case we must also remove the pullback from $X_1=X/\langle g^2\rangle$. Among odd characters only $i=3$ is fixed by $g^2$. Transfer identifies this part with pullback from $X_1$, also after taking $j$-invariants. This is the double cover of $B$ defined by $M\chi^3$, with the negative action on its odd holomorphic form. Repeating the count for $m=1$, $b=6$ gives Euler number $32$ and geometric genus one for $Y_1$ with irregularity zero. Its sheet-odd lattice is negative definite of rank eight, hence rationally $-I_8$ by the same determinant and local calculation. Removing six differences leaves $-I_2$. The degree-three pullback therefore contributes $\langle-3,-3\rangle$ with the half-cup convention on both sides. Its perpendicular is $V_3$ by cancellation, since $3I_4\simeq I_4$ by quaternion multiplication by $1+i+j$. The removed spaces are of type $(1,1)$, proving the claim.
\end{proof}

\begin{proposition}\label{rank}
The period differential of $U_X$ has rank six on a nonempty open for each $m$.
\end{proposition}
\begin{proof}
Projection to the $\chi$ character on the cyclic cover identifies the $j$-fixed part of the primitive pair with one of the two eigenspaces over $\C$. Its components are
\[
 H^q(B,\Omega_B^p(\log D)\otimes M^{-1}\chi),\qquad p+q=2.
\]
Indeed near $w^2=x$ the sheet-odd forms are generated by $w$ times logarithmic forms in $dx/x,dy$. Taking the character supplies the remaining flat twist. Put $J=T_B(-\log D)$. For the holomorphic line generated by $\theta\in H^0(M\chi)$ the period differential is induced on $H^1$ by
\[
 J\xrightarrow{\ \theta\ }J\otimes M\chi
         \simeq\Omega_B^1(\log D)\otimes M^{-1}\chi .
\]
For a local equation $f$ of $D$, a logarithmic field satisfying $v(f)=af$ lifts to $v+(a/2)w\partial_w$. Contraction with the odd two-form gives the displayed map by the rank-two determinant identity, using an invariant volume form. This computes the Kodaira--Spencer action on the character component.

For precision, the tangent space of our family is all of $H^1(J)$. The sequence
$0\to J\to T_B\to K_D\to0$ gives the section quotient $H^0(K_D)/H^0(T_B)$ and the kernel of $H^1(T_B)\to H^1(K_D)$. Compose the normal map with the boundary of $0\to\cO_B\to M^2\to K_D\to0$. The composite is contraction by $c_1(M^2)$, since differentiating local equations and subtracting on overlaps gives logarithmic derivatives of the transition functions. In degree zero it is an isomorphism onto $H^1(\cO_B)$ by ampleness. Hence the section directions $H^0(M^2)/\C d$ give the entire three-dimensional quotient. In degree one, $H^1(K_D)\simeq H^2(\cO_B)$, and the kernel is the three-dimensional polarized deformation space. Every such deformation lifts to the projective bundle of sections by ample vanishing. The symmetric theta choice and torsion choices are discrete and locally unobstructed. This gives the assertion about the tangent space.

Put $F=(\theta=0)$, a smooth genus-two curve with $\operatorname{Pic}^0(B)\simeq\operatorname{Pic}^0(F)$ by the theta description of an indecomposable principally polarized surface \cite{bl}. Write $K_F=K_0$, $\eta=\chi^{-2}|_F$. In particular $\eta$ is nontrivial, of order $m$. The restrictions of $M\chi,M^2,M\chi^{-1}$ are respectively $K_0,K_0^2\eta,K_0\eta$. A nonzero $\theta'\in H^0(M\chi^{-1})$ has nonzero restriction $t$ to $F$. By ample vanishing $d|_F$ ranges over all sections of $K_0^2\eta$, with kernel $\C\theta\theta'$. Fix a general such section $f$, with four simple zeros $Z$ avoiding the zeros of $t$. This is possible since the degree-four system is base point free by Riemann--Roch.

The cokernel sheaf of multiplication by $\theta$ is $(J\otimes M\chi)|_F$. Its sections are the kernel of the four-by-four tangency map
\[
 A_d:H^0(K_0)^2\longrightarrow H^0(Z,K_0^3\eta|_Z),
 \qquad v\longmapsto (\partial_v d)|_Z .
\]
This follows from the normal sequence restricted transversely to $F$ in invariant coordinates. Replacing $d$ by $d+\lambda\theta\theta'$ adds $\lambda A'$ with
$A'(a,b)=t(a\theta_1+b\theta_2)|_Z$. The invariant normal derivatives $\theta_1,\theta_2$ of $\theta$ form a basis of $H^0(K_0)$ since the translation stabilizer is finite. Their products span $H^0(K_0^2)$ by the genus-two canonical pencil. Restriction of the latter space to $Z$ is injective since $K_0^2(-Z)=\eta^{-1}$. Thus $A'$ has rank three and its kernel is spanned by $(\theta_2,-\theta_1)$, a nowhere vanishing section of $T_F\otimes K_0$. The image of this section under $A_d$ is a nonzero constant times $d_F f|_Z$. If the latter lay in the image of $A'$, there would be $h\in H^0(K_0^2)$ with $ht|_Z=d_F f|_Z$. The meromorphic one-form $ht/f$ would have exactly four simple poles, each of residue one, contradicting the residue theorem. The cubic coefficient of $\det(A_d+\lambda A')$ is therefore nonzero. The cokernel sheaf has no sections for general $d$, proving injectivity of the period differential. The target domain has dimension six.
\end{proof}

\section{A product of two curves}\label{dom}

\begin{proposition}\label{dompr}
After shrinking the parameter base and taking an \'etale multisection, the surfaces $X$ are dominated by a product of two smooth projective curve families as in Proposition~\ref{transport}.
\end{proposition}

\begin{proof}
We give the half-sum argument of \cite[\S4]{oa}, related to the tetragonal construction \cite[\S2]{donagi}. Only the last lifting step uses $B'$.

\paragraph{The four pairs above a general direction.}
Here $D$ is a smooth connected curve of genus five. Its quotient $C$ by inversion has genus three and the connected \'etale cover is defined by a nonzero $\epsilon\in\operatorname{Pic}^0(C)[2]$. The two invariant differentials on $B$ restrict to a basis of the odd differentials of $D$, since $D$ generates $B$ and the odd dimension is two. They have no common zero. Thus the Gauss map recording the translated tangent direction of $D$ is the cover followed by the degree-four pencil $|K_C\epsilon|$.

For general data no member of that pencil has all multiplicities even. In fact the map of our six-dimensional parameter space to principally polarized threefolds with a nonzero two-torsion point given by $(J(C),\epsilon)$ has countable fibres. Torelli \cite[Chapter~3, Theorem~2.2]{huy} fixes $C$, leaving only finitely many choices of double cover. Maps of the fixed $D$ to $B$ use quotients of $J(D)$ followed by translation. The connected kernel is specified by rational homology and the further isogeny choices are countable. Equivariance under inversion determines twice the translation, and the polarization class is determined by the image of $D$. The remaining data are finite. Countable algebraic fibres have dimension zero. The target is irreducible of dimension six, by connectedness of Siegel space and symplectic transitivity on nonzero vectors modulo two. Thus each component dominates.

For a theta characteristic $\kappa$ of $C$, a doubled member exists precisely when some $\alpha$ with $2\alpha=\epsilon$ lies on the symmetric theta divisor defined by $h^0(\kappa\alpha)>0$, by the description of the canonical polarization \cite[\S6, especially Summary~6.11]{milnej}, \cite[Chapter~II, \S3]{theta}. Indeed for a member $2A$ take $\alpha=\cO_C(A)\kappa^{-1}$. Conversely a section of $\kappa\alpha$ squares to give the doubled member. Riemann--Roch gives symmetry under $\alpha\mapsto\alpha^{-1}$. This is a closed condition on the target. After finite level it is incidence of finitely many sections with a theta divisor, independent of translation of the latter by two-torsion. On a product of three elliptic curves take $\epsilon$ nonzero on all three factors. Every half has order four on each factor and misses the product theta divisor. The closed condition is therefore proper. We can also take $D$ with trivial translation stabilizer. A stabilizer lies in $B[2]$ and each nonzero such point acts nontrivially projectively on the system by nondegeneracy of the theta group pairing \cite{bl}.

\paragraph{Compatible halves.}
On a disc of regular values label the sheets of $D$ by $\{\pm x_1,\ldots,\pm x_4\}$. A selection $A$ takes one point from each pair. Choose one half of the sum for one selection. Extend it to a function $h$ of all selections by subtracting $p$ when changing $p$ to $-p$. The flips commute and square to the identity. Thus
\begin{equation}\label{flip}
 2h(A)=\sum_{p\in A}p,\qquad
 h(A)+h(A')=\sum_{p\in A\cap A'}p .
\end{equation}
The assignment choices form a finite \'etale torsor for the constant group $B[2]$ over the regular open. This follows by taking the halves on the selection cover and identifying by the flip rule. Around each omitted value choose a lift of each point of the central unsigned fibre and use all sheets specializing to that lift. This gives an invariant selection locally, whose sum extends across the disc. It admits a local half since $[2]$ is \'etale. The local monodromy on the torsor is a translation with a fixed point and is therefore trivial. The two parity classes of selections are likewise fixed. Both covers extend \'etale over $\PP^1$ and are trivial there. Hence we can choose one global algebraic assignment and label the two parities. The degree-eight covers for each parity complete to smooth, possibly disconnected curves $C_+,C_-$ with maps $h_\pm$ to $B$. The differential of a half-sum is one half of the signed sum of the differentials $dx_i$, hence is in the recorded tangent direction.

\paragraph{Nonconstant sums.}
No nonempty signed partial sum is constant on a disc. This is clear for one sheet. Two would give a translation stabilizing $D=-D$, and a zero translation would identify distinct pairs. For three, transitivity on the unsigned sheets gives four relations, one omitting each index. Their matrix reduces modulo two to the all-ones matrix minus the identity. Its square there is the identity, so the integral matrix defines an isogeny on $B^4$, forcing all sheets to be constant. Two four-term relations differing up to more than an overall sign would give twice a shorter relation by subtraction. Constancy of twice a sum implies constancy of the sum by finiteness of multiplication by two. Thus a four-term relation determines a selection up to complement. Every local monodromy fixes some signed sheet since each partition of four that is not all even has a singleton and the double cover is \'etale. It cannot exchange that selection and its complement. The local monodromies generate since the base is a punctured sphere. The invariant selection contradicts connectedness of the eight-sheet cover.

In particular each component maps nonconstantly. No image component for one parity is the translate of the negative of one for the other. Otherwise paired general image points have the same tangent direction, hence the same parameter, and \eqref{flip} gives a constant sum of one or three sheets. It follows that addition
\[
    F:C_+\times C_-\longrightarrow B,\qquad (x,y)\longmapsto h_+(x)+h_-(y)
\]
is finite. A curve in a fibre would project surjectively on both of its component factors, giving just such opposite translates.

\paragraph{Degree and ramification.}
For either parity the eight sign vectors obey $\sum_\tau\tau_i\tau_j=8\delta_{ij}$. On each regular disc the sum of pullbacks of an invariant real two-form under the half-sums therefore equals twice the sum of its pullbacks under the four $x_i$. This is its sum over the sheets of $D$. Integration gives $(h_\pm)_*[C_\pm]=[D]$, as invariant forms represent all the degree-two cohomology of $B$. Intersecting one image cycle with a general translate of the opposite of the other gives $\deg F=D^2=8$ in total.

For a general signed point $x$ of $D$ take the four plus selections containing $x$ and pair each with the selection agreeing just at $x$. By \eqref{flip} these give four distinct local branches above $D$, each mapping locally isomorphically onto $D$. Both factor differentials lie in its tangent direction along each branch. A local equation of $D$ therefore pulls back to a function with vanishing first derivative there, of multiplicity at least two. Every component above $D$ dominates $D$ by finiteness. The sum of multiplicities times residue degrees is eight, so these branches exhaust the degree and all multiplicities are two.

\paragraph{Lifting and spreading.}
Choose one connected component in each factor. Lift the two maps separately through the \'etale isogeny $B'\to B$ by connected finite covers. Their addition $F'$ is still finite surjective and $F'^*\pi^*D=2A$ for an effective Cartier divisor $A$ with integer multiplicities. Divide the pulled-back branch section by the square of the canonical section of $\cO(A)$. This gives a nonvanishing section of $(F'^*L(-A))^2$. Its square roots define an \'etale double cover with a morphism to $X$, by multiplying back by the canonical section. The character of the fundamental group of the product is the sum of the two factor characters. Kill them by separate connected \'etale covers and take a section. The resulting map to $X$ is dominant and generically finite since its composite to $B'$ is finite surjective and $X$ is irreducible.

Finally parameterize the two embedded smooth connected projective curves and the graph of the morphism by countably many finite-type Hilbert spaces. The graph condition is locally closed after stratification, and dominance is detected by positive top self-intersection of the pullback of an ample bundle. The images cover an open over $\C$, so Baire's theorem applied to their Zariski closures shows that one stratum dominates. A closed point of its generic fibre gives a generically finite multisection, \'etale after shrinking in characteristic zero. Pull back the universal curves and graph there. The resulting period map still has full differential by Proposition~\ref{rank}.
\end{proof}

\section{A K3 family over the original line}\label{pencils}

Fix the abelian data and take a general line of sections $d_0+t d_1$ with regular leading member $d_1$. Assume that at some regular parameter $U$ has no nonzero rational class of type $(1,1)$ and the period derivative is nonzero. We explain how to choose the line at the end of the proof. In this and the next section the letters $s,u$ used for curve coordinates are independent of the constants in \eqref{pair}.

\begin{proposition}\label{pencil}
On a nonempty open $O\subset\A^1_t$ there is a smooth projective K3 family $\cS^0$ with $U$ as a flat isometric Hodge summand of its second cohomology. For general $s$, both this family and $\cX$ have uniruled threefold models after $t=s+u^2$.
\end{proposition}

We prove the proposition in steps, following \cite[\S5]{oa}, \cite[Proposition~3.1]{ridge} and \cite[\S12]{pm}. The field of definition over $\C(t)$ and the extension of the Hodge line at the critical values are important for the comparison.

\subsection{Lattice and local monodromy}

Let $A=N^*/N$ for the lattice of Lemma~\ref{latt}. If $n=\dim_{\mathbb F_2}A\ge5$, take the discriminant pairing $b$ and put $\beta(x,y)=2\widetilde b(x,y)\bmod 2$ using any half-integral lift of $b(x,y)\in\Q/\Z$. On the kernel of $x\mapsto\beta(x,x)$ the pairing is alternating. Lifting a Lagrangian modulo the radical gives a totally isotropic subspace of dimension at least two. On it the discriminant quadratic form in $\Q/2\Z$ takes integral values modulo two and is additive. Some nonzero element therefore has square zero modulo two. Adjoining this element gives an even overlattice with discriminant $H^\perp/H$ for the line $H$ it generates. The monodromy still acts trivially on the discriminant. Repeat until the length is at most four. Nikulin's embedding criterion \cite[Chapter~14, Theorem~1.12]{huy} embeds the resulting lattice primitively in $\Lambda$, since the complement has signature $(1,5)$ and rank at least the length plus two. Extend the monodromy by the identity on the complement using unimodular gluing. Fix a primitive positive integral vector $h$ there. Integral $(-2)$-roots in $N$ remain integral roots, and their reflections extend by the same formula. Giving the extended lattice the period line of $U$ now defines integral K3 period data.

\begin{lemma}\label{inertia}
Finite critical values have monodromy a product of reflections in orthogonal roots of $N$. The period extends to an interior point after a quadratic base change there and the limiting vector is orthogonal to the roots. Infinity has monodromy $-1$ on $N$ and also has an interior limit after a quadratic change.
\end{lemma}
\begin{proof}
A general hyperplane pencil of the Kummer quartic has two possible critical events. A transverse smooth contact gives a pair of nodes of $D$ exchanged by inversion. Passage through a single Kummer node gives one fixed node of $D$. Indeed, planes through a specified node form a plane in the dual space. A general such section is transverse to the projectivized tangent cone. On the smooth locus, conormal projection to a dual surface is generically separable, and biduality recovers a unique contact point at a general dual point. Full differential there means a nondegenerate quadratic contact. A smaller dimensional image is avoided. The node planes and the smooth-contact component are distinct, and a general line avoids all the bad subsets of codimension at least two and meets the divisors transversely. The singularities smooth to first order. The \'etale isogeny gives disjoint lifts, grouped into exchanged pairs and fixed points.

An exchanged pair gives one smoothing $z^2=xy+t$ in $Y$, with local coordinate $t$ centered at the critical value. The Picard--Lefschetz sphere is an integral root negated by $\delta$. At a fixed point one may use
\[
 z^2=x^2+y^2+t,\qquad j(x,y,z)=(-x,-y,\pm z).
\]
The equivariant coordinates follow by writing the even branch function minus its constant as a quadratic expression with an even invertible symmetric matrix and making a holomorphic linear change depending evenly on $(x,y)$. At positive sign use $a=x^2,v=y/x$ on the Kummer resolution. The equation $z^2=a(1+v^2)+t$ gives two disjoint node smoothings at $v=\pm i$. Both roots lie in $N$. At negative sign $j$ is antipodal on the upstairs vanishing sphere, so its class has no $j$-invariant part. The additional blowup class in $Y$ is sheet-invariant. Locally the equation in this case is $(xz)^2=a(a(1+v^2)+t)$.

To check exhaustiveness, before removing the nonprimitive characters the $j$-invariant sheet-odd part upstairs contributes one negative monodromy eigenline per exchanged pair, one per positive fixed point and none per negative fixed point. This is Picard--Lefschetz on $X$, since the nodes are disjoint and $j$ has degree $+1$ on the positive-sign sphere. Each affected positive exceptional difference downstairs contributes one more negative eigenline as its two labels are exchanged by the square root of $t$. On the remaining differences monodromy is trivial. This accounts for the whole involution on $N_\Q$ by the blowup decomposition. The orthogonal roots found above span precisely the negative eigenspace. In particular for $m=3$ the three points above a fixed node consist of one fixed point and one exchanged pair, both included in this count.

After the quadratic change $t=w^2$, a simultaneous resolution of an upstairs node in coordinates $xy=(z-w)(z+w)$ is given by blowing up $(x,z-w)$. The two charts have coordinates $(x,(z-w)/x,w)$ and $((x/(z-w)),y,w)$, smooth over $w$. The residue form $dx\wedge dz/x$ becomes a regular nowhere vanishing relative two-form, as is seen also from $-dy\wedge dz/y$ in the second chart. These modifications glue to the unchanged complement. The holomorphic line in $U_X$ has frame
\begin{equation}\label{frame}
    \theta_+\Omega/z,\qquad 0\ne\theta_+\in H^0(B',L)^{j=+},
\end{equation}
where $\Omega$ is an invariant two-form. It extends on the resolution by the residue calculation and is nonzero on the central fibre, as can be tested away from the branch and theta divisors. Even if the actions do not lift to the chosen resolution, their flat cohomological actions preserve the limiting Hodge filtration by continuity. The nonzero central form has positive norm, giving an interior limit for the period. It is fixed by local inertia because \eqref{frame} was single-valued before the base change and extends with nonzero value. Thus all negative monodromy eigenvectors are orthogonal to it. At infinity rescale $z$ by $\sqrt{1/t}$. The limiting cover is smooth and continuation changes the sheet, acting as $-1$ on $N$.
\end{proof}

\subsection{What descends through a root wall}

Fix the component of the period domain in $h^\perp$ and its stabilizer in the integral isometries fixing $h$. Use the quotient stack $\mathcal P_h$. This is the group acting trivially on the discriminant of $h^\perp$ and preserving the component, by gluing with $\Z h$. The marking torsor and the period line give a map to this stack. We use the morphism
\[
    \mathcal P_h\longrightarrow\mathcal M_h
\]
to primitively polarized K3 surfaces with at worst rational double points (ADE surfaces), and the surjective \'etale period map to $\mathcal P_h$ from smooth primitively quasi-polarized K3 surfaces \cite[\S\S1.6--1.8 and Lemma~1.12]{dlfv}. A quasi-polarization here is big and nef. For surjectivity realize the marked period and choose a chamber containing $h$ in its closure \cite[Chapter~6, Theorem~3.1 and Chapter~8, Corollary~2.9]{huy}. The composite contracts exactly the curves perpendicular to it. We record two compatibilities of the stack morphism.

First, the Hodge line of the contraction pulls back to the marked period line with its action on vectors. On a full smooth \'etale period chart the relative forms agree over the isomorphism locus of contraction. The exceptional curves occur only over walls, so their union has codimension at least two in the smooth total space. The isomorphism of canonical lines extends and fibrewise is crepant. The comparisons agree on the overlap of two charts since they agree on the dense ample locus by Torelli and the overlap is reduced. This proves the claimed equivariance even on a family entirely contained in a wall.

Second, at a period $[\omega]$ the kernel on stabilizers is generated by the reflections in the roots perpendicular to $h,\omega$. For a single root take a general point of its mirror with rational Picard space generated by $h$ and the root. The reflection fixes the period vector. Its image as an automorphism of the contraction lifts uniquely to the minimal resolution, fixes $h$ and fixes the effective sign of the root. It is the identity on the transcendental space since it fixes the holomorphic form and that Hodge structure is simple. Indeed a polarizable K3-type structure without rational $(1,1)$ vectors admits no proper Hodge splitting. Torelli \cite[Chapter~7, Theorem~5.3]{huy} now gives the identity automorphism. By separatedness this equality holds along the whole mirror. Conversely any stabilizer takes the ample chamber of the resolution to one incident to $h$. The root reflections through $h$ act transitively on these chambers \cite[Chapter~8, Proposition~2.6]{huy}. After composing with them the stabilizer comes from an actual automorphism by Torelli. If its contraction is the identity, that automorphism is the identity on a dense open, proving the kernel assertion.

\subsection{Algebraization and the generic fibre}

Take a double cover of the projective parameter line branched at the finite critical values and infinity, including an auxiliary regular branch point if necessary to make the number even. Lemma~\ref{inertia} and the lattice extension give a holomorphic map of the compact covering curve to $\mathcal P_h$ with descent data. In local flat coordinates the periods extend to the interior and equivariance extends by continuity. The stack morphism gives a proper flat analytic family of polarized ADE surfaces with the same descent data.

Here are details ensuring projectivity. The polarizing Picard class has local ample representatives. Their ratios on overlaps come from the base by fibrewise triviality, cohomology and base change, and evaluation. The obstruction to gluing is scalar in $H^2(\widetilde C,\cO^*)=0$ for the smooth compact covering curve $\widetilde C$, by the exponential sequence. A high power of a glued bundle embeds the family in a projective bundle by relative ampleness and compactness. GAGA \cite{gaga} algebraizes that vector bundle, the image ideal and the deck action. The total family is normal by flatness with normal fibres over a smooth curve. The finite quotient is normal projective, using the tensor product of the translates of an ample bundle. Over the regular open away from branch values this is ordinary descent.

Resolve the generic contraction over $\C(t)$. The projective minimal resolution exists over that field, since over a finite Galois extension the minimal resolutions are uniquely isomorphic over the surface. The resulting descent datum is effective by the norm of a relatively ample bundle. Spread the resolution to a smooth projective family $\cS^0$ over an open $O$ in the original line. Shrink so the exceptional configuration is locally constant and only persistent root walls occur. For the latter, mirrors of roots perpendicular to $h$ are locally finite in the domain. On a compact set the roots are bounded in any fixed Euclidean metric by negative definiteness on the complements of the positive three-planes spanned by $h$ and the period. A finite covering of the compact parameter cover by relatively compact period charts leaves only finitely many isolated wall intersections, by the identity principle.

To see the summand $U$ on $\cS^0$, note that every persistent root has zero projection to $U$. Its projection stays of type $(1,1)$ along continuation to the chosen period with no such rational classes. For a resolution $\rho:S'\to Z$ of an ADE fibre,
\[
  \rho^*H^2(Z)=\langle\text{exceptional curves}\rangle^\perp
                    \ \subset H^2(S')
\]
and pullback is injective. Indeed the exceptional trees have vanishing first cohomology and the degree-two restriction matrix on their components is negative definite. These pullbacks preserve the pairings and are flat on the open, shrinking by constructibility. A local lift through the smooth quasi-polarized period stack therefore places $U$ in the cohomology of the contraction. Two lifts compared over that contraction differ in marking by the kernel just calculated. Every generator fixes $U$ pointwise. The local maps glue and pull back to an isometric Hodge summand on $\cS^0$.

\subsection{The two threefolds}

Now make $t=s+u^2$ for general $s\in O$. Use a component of the normalization of the base change of the previous double cover and the literal pullback of its algebraic family. Its quotient by the group of that component over $\PP^1_u$ has generic fibre the base change of the preceding contraction. Indeed the new covering field is the compositum of the previous one with $\C(u)$, and restriction of the original descent datum is precisely descent of the base-changed generic fibre. In particular this quotient is birational to the square pullback of our fixed $\cS^0$. The monodromy at infinity has been killed. At all remaining ramification points inertia acts trivially on the central contraction by the root-kernel calculation.

For clarity, in completed local rings at such a point write $w$ for the parameter upstairs and $w^2$ for the parameter downstairs. Inertia acts trivially modulo $w$ on the ring $A$. Every anti-invariant element is divisible by $w$, and its quotient is invariant since $w$ is regular by flatness. Thus with $R=A^{\rm inv}$ one has
\[
  A=R\oplus wR,\qquad R/(w^2)\simeq A/(w).
\]
For the second identity use averaging to lift a central class and $R\cap wA=w^2R$ from the first identity. Thus $R\otimes_{\C[[w^2]]}\C[[w]]=A$. The quotient is flat since it is torsion free over the local parameter ring. In particular it has reduced ADE fibres. These assertions can be checked after completion. Write $f:Z\to\PP^1_u$ for the normal projective quotient. The relative dualizing sheaf is invertible and commutes with this base change by flatness with Gorenstein fibres. Its direct image $\lambda$ is a line bundle commuting with base change, and evaluation $f^*\lambda\to\omega_{Z/\PP^1}$ is an isomorphism by the fibrewise statement.

By the Hodge-line comparison, \eqref{frame} is a nonvanishing frame at finite values. At a critical value this assertion follows on the resolving cover from Lemma~\ref{inertia}. Its coefficient relative to a pulled-back local frame of $\lambda$ is an invariant holomorphic unit, hence a unit downstairs. Near infinity put $v=1/u$ and $z'=z/u$. Then
\[
  (z')^2=d_1+(d_0+s d_1)v^2,\qquad
  \theta_+\Omega/z=v\,\theta_+\Omega/z'.
\]
The second frame is nonzero at $v=0$. It follows that $\lambda=\cO(1)$ and $\omega_Z=f^*\cO(-1)$. For a projective resolution $p:\widehat Z\to Z$ and ample bundle $A$ on $Z$,
\[
  K_{\widehat Z}\cdot(p^*A)^2=-(A|_{Z_u})^2<0
\]
by the projection formula, since the discrepancy divisors have images of codimension at least two. The square of a nef divisor pairs nonnegatively with every pseudo-effective divisor. Hence the smooth projective model is uniruled by \cite[Corollary~0.3]{bdpp}.

For $\cX$ the equation $z^2=d_0+s d_1+u^2d_1$ is generically a smooth conic over $B'$ after trivializing $L$ and homogenizing. It is geometrically rational over the generic point and splits over a finite extension. Thus this threefold too is uniruled. This completes the proof of Proposition~\ref{pencil}.\qed

\section{Algebraicity of the comparison}\label{compare}

Use $S=\cS^0$, $X=\cX$ over $O$ in this section. Their morphisms to $O$ are denoted by $f,g$. Define
\[
   a:R^2 f_*\Q\longrightarrow P R^2g_*\Q
\]
by orthogonal projection onto $U$ followed by the marking $U\to U_X$. This is a morphism of variations by construction, with no algebraicity assumed. We give the two substitutions of \cite[\S6]{oa} using the projected boundary argument of \cite[Theorem~12.9]{pm}. We need only the fibrewise conclusion.

\begin{lemma}\label{noc}
On every connected finite \'etale cover of any nonempty Zariski open of $O$, $P R^2g_*\Q$ has no invariant vector.
\end{lemma}
\begin{proof}
By the fixed-part theorem \cite[Theorem~4.1.1 and Corollary~4.1.2]{del}, invariants form a constant Hodge subvariation. At all but countably many parameters the variation is simple. Indeed in flat coordinates on the universal cover, each nonzero rational vector is perpendicular to the holomorphic line only at a discrete set by the assumed point of the pencil. Simplicity follows from polarizability and the unique holomorphic line. Thus a nonzero fixed part would be the entire system. The period is nonconstant, also after any of the indicated covers.
\end{proof}

\begin{lemma}\label{three}
Every rational Hodge map on third cohomology between smooth projective uniruled threefolds is realized in that degree by a correspondence.
\end{lemma}
\begin{proof}
Such a threefold is dominated generically finitely by a rational map from $T\times\PP^1$ for a smooth projective surface $T$. One can cut the parameter space of a covering family of rational curves down to a surface and split the rational curves by a generically finite cover. Resolve by successive smooth blowups. Pullback and degree-normalized pushforward split the target. The degree-three cohomology before the blowups is $H^3(T)\oplus H^1(T)(-1)$. A point blowup adds no term and a curve blowup adds $H^1(C)(-1)$ with algebraic inclusion and projection by the exceptional divisor formula. For a smooth ample curve $C\subset T$, restriction followed by Gysin is hard Lefschetz from $H^1(T)(-1)$ to $H^3(T)$. A Hodge retraction of restriction and a Hodge section of Gysin exist by polarizability. Both are algebraic on these degrees. Their tensors by duality are divisor classes in $H^1(C)\otimes H^1(T)$ in the appropriate order. We have split the threefold cohomology by algebraic maps through sums of twisted $H^1$ of curves. Hodge morphisms between those sums are realized by divisors by Lefschetz, giving the claim.
\end{proof}

\subsection{A cohomological kernel and the first substitution}

The tensor of $a$ is a flat class in degree four of $S\times_O X$ on the fibres. Deligne's global invariant cycle theorem \cite[Theorem~4.1.1(ii)]{del} lifts it to the cohomology of a smooth projective compactification. Indeed restriction onto the invariants is a surjection of polarizable pure Hodge structures, so it has a Hodge section and we choose a rational lift of type $(2,2)$. Denote by $A$ its restriction to the open. It yields cohomological actions $A_J$ after smooth varieties $J$ are mapped to $O$, using pullback, cup product and proper integration along the first surface. If a smooth divisor of $J$ maps to $b$, the projection formula gives
\begin{equation}\label{gysin}
 P A_J\, i_{S*}(\xi\boxtimes 1)=i_{X*}(a_b\xi\boxtimes 1),\qquad \xi\in H^2(S_b),
\end{equation}
for the two inverse divisor inclusions. The restricted kernel is pulled back from the fibre at $b$. This explains why no extra components of the lift contribute here. The lift is used only in cohomology.

For $s\in O$, write $I_s=\{u\in\A^1:s+u^2\in O\}$. For either family $Y=S,X$, let $E_s^Y=Y\times_O I_s$. Take projective models over $\PP^1_t$ preserving $Y$ over $O$, pull them back by $[u:w]\mapsto[u^2+sw^2:w^2]$ with $s$ varying, and resolve the component containing the open, preserving that open. By generic smoothness, over a common nonempty open $G\subset O$ there are smooth projective families $Z_s^Y$ of threefolds containing $E_s^Y$ as the entire inverse image of $I_s$. We may take the fibres connected by the geometrically integral generic fibre and shrink so that Proposition~\ref{pencil} applies.

After possibly shrinking $G$, there is a single class $\Gamma\in\CH^3(Z^S\times_G Z^X)$ with
\begin{equation}\label{h3}
 P\,{\rm res}_X\Gamma_{s*}=P A_{I_s}{\rm res}_S
 \quad\text{on }H^3(Z_s^S)\quad\text{for every }s\in G .
\end{equation}
For fixed $s$, take the graph of the map from $E_s^S\times_{I_s}E_s^X$ to the compactification used for $A$. Close it over $Z_s^S\times_{\PP^1_u}Z_s^X$ and resolve, preserving the open. The result is a smooth projective fivefold. Pull back the chosen lift, cup with the pullback from $Z_s^S$ and push to $Z_s^X$. The degree shift is zero and the map on degree three is Hodge. Over $I_s$ this operation is exactly the one on the right before applying $P$, since the maps to the threefolds are proper and there are no extra points above $I_s$. Lemma~\ref{three} provides a cycle giving \eqref{h3} at that $s$.

The equality is flat in $s$. The finitely many omitted points $u^2=c-s$ for $c\in\A^1\setminus O$ move without collisions on $G$, with infinity also omitted. A local isotopy of the punctured spheres trivializes the bases. Above these, the pulled-back proper smooth surface bundles are topologically locally trivial in the parameter since the parameter disc contracts. Restriction from the compact models, cup with the global kernel and integration along the proper projection all give maps of local systems. By Lemma~\ref{hilbert} a successful parameter component dominates $G$. Spread a closed point on its generic fibre to a finite \'etale multisection and average by trace. The equality is linear, so this gives $\Gamma$ on a common open $G$ fixed from now on.

\subsection{The second substitution and the boundary}

Fix $b\in G$. Set $V_b=\{v\in\A^1:b+v^2\in G\}$ and form the smooth surface
\[
 Q_b=\{u^2+v^2=(t-b)w^2\}\subset O_t\times\PP^2_{[u:v:w]} .
\]
The point $[1:0:0]$ is absent, so $[v:w]$ is a morphism to the projective line. Smoothness follows by eliminating $t$ for $w=1$ and by the partials in $u,v$ at infinity. Write $Q_b^\circ$ for the inverse image of $V_b$, and $X_Q=X\times_O Q_b$, $X_Q^\circ=X\times_O Q_b^\circ$. Over $V_b$ we use $s=b+v^2$. In the family $Z^S\times_G V_b$ there are two closed immersions
\[
 j_\pm:S_b\times V_b\hookrightarrow Z^S\times_G V_b,
                       \qquad u=\pm i v,\quad t=b .
\]
Indeed they are sections in the $u$ coordinate and are proper over $V_b$. The target open $X_Q^\circ$ is contained in $Z^X\times_G V_b$. Restrict the base-changed $\Gamma$ to this target open and pull back on the source by $j_+$ minus the pullback by $j_-$. The result on $S_b\times X_Q^\circ$ has codimension three. Take any cycle extension $B$ on $S_b\times X_Q$ by closure. These pullbacks are on smooth ambient varieties, using refined intersection \cite[\S\S1.8, 6.2, 6.6]{fulton}.

For $\xi\in H^2(S_b)$ put
\[
 \alpha=(j_{+*}-j_{-*})(\xi\boxtimes1)\in H^4(Z^S\times_G V_b).
\]
It restricts to zero on every threefold fibre over $v$. To prove this, pair with any class of $H^2(Z_s^S)$. Its restrictions to the surfaces over $I_s$ are flat. Join $u=iv$ to $u=-iv$ by going over a path from $b$ to $s$ in $O$ and retracing it on the other sheet. The projected loop is null-homotopic so the two restrictions in $H^2(S_b)$ agree. At $v=0$ the two points coincide and the two section intersections with the fibre are individually transverse. The assertion follows by Poincar\'e duality.

For a bundle over $V_b$ with locally constant direct images the canonical exact sequence is
\[
 0\longrightarrow H^1(V_b,R^3)\longrightarrow H^4
         \longrightarrow H^0(V_b,R^4)\longrightarrow0 ,
\]
because the base has the homotopy type of a graph. It applies also to $X_Q^\circ$ by the moving puncture argument. The two operations of \eqref{h3} over $V_b$ agree on the left term for source $Z^S\times_G V_b$ and target $X_Q^\circ$, since they agree on the sheaf $R^3$. More explicitly, pullback, cup with a global kernel and integration along a smooth proper projection give a composite of degree zero on the derived direct images over $V_b$. Restriction to an open is also over that base. Functoriality of Leray, or canonical truncation, gives their actions on the left term, without choosing any splitting. Thus their values on $\alpha$ agree. On one side the projection formula gives $P B_*\xi$ restricted to $X_Q^\circ$. On the other side \eqref{gysin} gives the restriction of
\[
 \beta=(k_{+*}-k_{-*})(a_b\xi\boxtimes1)\in P H^4(X_Q),\qquad
 k_\pm:X_b\times L_\pm\hookrightarrow X_Q,
\]
where $L_\pm$ are the complete lines $t=b,\ u=\pm iv$ in $Q_b$. The two sections are used individually even where they meet.

The boundary of $X_Q^\circ$ in $X_Q$ consists of disjoint smooth divisors. At infinity they are two copies of $X$ over $O$. At finite excluded $v$ they are the pullbacks of $X$ to $I_c$ for $c=b+v^2\notin G$. Each such divisor $D'$ is a proper smooth surface family over an affine curve $J$. Leray and $P R^1g_*=0$ give
\[
   P H^2(D')=H^0(J,(P R^2g_*\Q)|_J)=0 .
\]
Indeed for $I_c$ delete the possible branch point and use Lemma~\ref{noc} on the resulting finite \'etale cover. The projector preserves each boundary component and commutes with Gysin. Localization thus gives an injection $P H^4(X_Q)\hookrightarrow P H^4(X_Q^\circ)$, proving $P B_*\xi=\beta$ on the full space. This vanishing is what permits an arbitrary closure of the cycle.

Pull back $B$ to the two products with the complete lines, take their difference and integrate over the lines. Compose on the target with $P_b$. The result has codimension two on $S_b\times X_b$. Each line has self-intersection $-1$ since their sum is a fibre and they meet transversally once. The normal and transverse intersections pull back under the smooth family $X_Q\to Q_b$. The resulting action is therefore $(-1-1-2)a_b=-4a_b$. Dividing by $-4$ proves the required algebraic comparison for every $b\in G$.

\subsection{Order of choices}

\begin{proof}[Completion of the proof of Theorem~\ref{big}]
Work on the common open supplied by Propositions~\ref{rank} and~\ref{dompr} and take a local period isomorphism to a ball. In any prescribed subball avoid the given countably many proper closed analytic subsets and also the countably many rational hyperplanes of $V$. Baire's theorem permits this choice. Fix its abelian data and take a general line of sections through the chosen divisor. Such a line has the transversality of Lemma~\ref{inertia}. Projection of each discriminant surface from the chosen point outside it is generically finite and separable, and bad subsets of codimension two are missed by general directions. Choose a regular point at infinity. Normalizations of the section differ on a small disc by a unit with a holomorphic square root. The local disc thus lifts to our chart with the same period and a nonzero derivative. None of the exclusions contains this disc. Their intersections with it form a countable set.

Proposition~\ref{pencil} and the comparison just proved give a K3 surface and the required algebraic map at every point of the disc outside a finite additional set. Take a point outside the combined exclusions. This verifies the hypothesis of Proposition~\ref{transport} on every subball. The proposition proves Theorem~\ref{big}, hence also Theorem~\ref{curves}.
\end{proof}

\section{Products of different members}\label{mixed}

We now strengthen Theorem~\ref{curves}. We use \emph{all} the curves in that theorem at once, without requiring a common parameter or fixed $E$-similarity type.

\begin{theorem}\label{product}
Let $S_1,\ldots,S_k$ be any surfaces on the period curves of Theorem~\ref{curves}, allowing repetitions, either sign, different $a$ and Picard jumps. Rational Hodge holds in every degree on $S_1\times\cdots\times S_k$. For models over a common finitely generated subfield of $\C$, rational Tate holds on this product and after every finite extension.
\end{theorem}

For earlier work on mixed products see \cite{reduce,ten,rigid}. The row for $\Q(\sqrt2)$ in \cite[Table~1]{rigid} has finite quaternion ramification only at the dyadic prime. The series in \cite[Theorem~1]{long} includes ramification over the varying odd prime $p$. Two issues in passing from powers to products are algebraicity of maps between distinct transcendental structures and independence of the groups after identifying isomorphic structures. In our case the second issue only involves ternary orthogonal groups over the same real quadratic field and rank-one CM spaces over quadratic extensions of that field. For the first issue we give a more general argument. Varesco \cite[Theorem~4.5]{sim} treats rational similarities under Kuga--Satake hypotheses. For geometric constructions at multipliers $2,3,5$ see \cite[Theorem~1]{artsem}. The multiplier of an arbitrary Hodge isomorphism can be a nonscalar self-adjoint endomorphism \cite{mult}. For rational descent of weight-one intertwiners see \cite[\S7]{oa} and \cite[Proposition~4.2(a)]{rescale}. The latter proves isogeny in full generality and gives the pair assertion on Floccari's locus in Corollary~4.3. A related argument for products occurs in \cite[Lemmas~6.3--6.4]{withdrawn}. That paper was withdrawn. We use none of its results. Our comparison below imposes equations separately on the eigenspaces of the multiplier.

\subsection{The prescribed Kuga--Satake tensor}

We give a rational construction of the full tensor. This also makes the passage to Hodge maps between different surfaces more direct. We use the convention of \cite[\S1.1]{oa}, with $x^2=q(x)$ in the Clifford algebra $C(T,q)$ of the transcendental space. Put $M=C^+(T,q)$, its even part. For an orthonormal basis $p,r$ with $p+\sqrt{-1}\,r$ holomorphic, its complex structure is left multiplication by $pr$, with eigenvalue $\sqrt{-1}$ on type $(1,0)$. This is the weight-one Kuga--Satake Hodge structure \cite[Chapter~4, \S2]{huy}. Take an abelian variety $A$ realizing $M=H^1(A)$. For nonisotropic $w\in T$ the map to be realized is
\begin{equation}\label{standard}
       j_w:T(1)\longrightarrow\End(M),\qquad j_w(x)a=xaw .
\end{equation}
Algebraicity means that, after using a rational polarization of $M$ to convert this map to $T\to M\otimes M$, it is the action of a rational cycle in $\CH^2(S\times A\times A)$, with the usual projections understood.

We can work with $M$ as a Hodge summand of curve cohomology. Indeed restriction to a smooth complete intersection curve in $A$ is injective on degree one by weak Lefschetz. Use $A$ itself in dimension one. A Hodge retraction exists by polarizability and is realized in degree one by a divisor on the curve times $A$, by duality and Lefschetz. Thus algebraic tensors can be carried in either direction on the weight-one factors. When necessary the degree-one projector on $A$ is a polynomial in pullback by multiplication by two, which acts by $2^i$ on $H^i(A)$. On the curve summands all Hodge maps, including changes of polarization, are available by divisors. It follows also that algebraicity for one nonisotropic $w$ gives it for every $w'$ by postcomposing with right multiplication by $w^{-1}w'$. That multiplication commutes with the complex structure.

\begin{proposition}\label{exact}
For every surface in Theorem~\ref{big} the tensor \eqref{standard} is algebraic for all the choices above. The same holds with $T$ replaced by a rational subspace of $H^2(S)$ containing $T$ and itself admitting such an embedding.
\end{proposition}
\begin{proof}
Use the algebraic maps of Proposition~\ref{transport} at the moved period and the Hodge isometry of the original transcendental space with the moved one. For the stronger assertion, start with the given embedding of the larger subspace, move its period and apply Witt and Buskin to the whole subspace as in Proposition~\ref{transport}. Denote the chosen space in either case by $T$ for this proof. The chosen subspace is nondegenerate, since it contains the positive period plane and the plane has negative definite complement in the ambient $V_i$. Its perpendicular in $H^2(S)$ consists of divisors, so we can restrict by an algebraic projector. This gives on $T(1)$ an algebraic tensor $D$ with \eqref{sq}. Replace the weight-one space by $H=\operatorname{im} B$. This is nonzero and $B$ is invertible on it by the metric proof of Lemma~\ref{square}. The projection along $\ker B$ and the inverse on the image are rational Hodge maps, algebraic by divisors. On $H\oplus H$ put
\[
            c(x)=\begin{pmatrix}0&B^{-1}D(x)\\D(x)&0\end{pmatrix}.
\]
Then $c(x)^2=q(x)\id$. We have a unital rational representation $\rho$ of the full Clifford algebra. Moreover
\begin{equation}\label{we}
    \rho(pr)=c(p)c(r)=J_{H\oplus H}.
\end{equation}
Indeed $c(p+\sqrt{-1}\,r)$ has type $(1,-1)$, so kills the $(1,0)$-part. Multiplying by $c(p)$ gives \eqref{we} there and conjugation gives the other type.

The representation is faithful on $M$. In an orthogonal rational basis the even monomials span $M$ by reordering. Their images are mutually orthogonal for the trace pairing. In two different even words with distinct letters within each word, a letter occurring only once changes the sign on cyclic passage around the trace, exactly as in \eqref{word}. The square of each ordered word is a nonzero scalar times the identity, also for the empty word. This proves independence.

Choose a rational basis $h_1,\ldots,h_d$ of $H\oplus H$. The maps
\[
 I(a)=(\rho(a)h_i)_i,\qquad I_w(a)=(\rho(a)\rho(w)h_i)_i
 \quad\text{from }M\text{ to }(H\oplus H)^d
\]
are rational Hodge maps by \eqref{we}. No Hodge condition is imposed on $h_i$ or $w$. Faithfulness makes $I$ injective. Choose a rational Hodge retraction $R$ of $I$. As explained above $I_w$ and $R$ are algebraic on these degrees. Now
\[
              j_w(x)= R\, c(x)^{\oplus d} I_w
\]
since the middle operation gives $I(xaw)$ on input $a$. This realizes the exact tensor without separating half-spin constituents. In comparison, \cite[\S\S7--9]{oa} first recovers the tensor at full orthogonal Hodge group and restricts it at jumps.
\end{proof}

\subsection{Arbitrary changes of the cup form}

\begin{lemma}\label{pairmaps}
Let $S_1,S_2$ be projective complex K3 surfaces for each of which \eqref{standard} is algebraic for one nonisotropic vector. Then every rational Hodge morphism $T_1\to T_2$ is algebraic. In particular this holds for any two surfaces in Theorem~\ref{big}, even in different ambient spaces.
\end{lemma}
\begin{proof}
First the exterior trace proof of Proposition~\ref{return} applies to either $T_i$ with $D=j_w$ and $B=q_i(w)\id$. Indeed $j_w(x)^2=q_i(x)q_i(w)\id$, which gives \eqref{word} by the same reordering, and we may work on projected curve cohomology. Thus all Hodge endomorphisms of each $T_i$ are algebraic. This proves the ordinary Hodge implication of \cite[Theorem~1.1]{oa} by the same argument.

By simplicity a nonzero Hodge map $f$ is an isomorphism. Define the rational Hodge endomorphism $A$ of $T_1$ by
\[
       q_2(fx,fy)=q_1(Ax,y).
\]
It is self-adjoint and positive for the definite metric obtained by changing the sign of $q_1$ on the real $(1,1)$-space. Indeed $f$ preserves the two Hodge decompositions, so the same identity holds for the corresponding definite metrics. Its eigenvalues $\lambda$ are strictly positive and its eigenspaces $T_\lambda$ are mutually orthogonal. The period plane lies in one eigenspace, since the holomorphic line is preserved and all eigenvalues are real. Set $u=f A^{-1/2}$ using the positive real square root. This is a real Hodge isometry.

It induces a real algebra isomorphism $P=C^+(u):M_{1,\R}\to M_{2,\R}$. In particular
\begin{equation}\label{inter}
        P j_w(x) P^{-1}= j_{uw}(ux).
\end{equation}
A real map intertwining complex structures need not be in the real span of rational Hodge maps. We establish this stronger property of $P$ using only even left multiplications $L_{xy}$. For each eigenvalue impose on an unknown map $R$ the equations
\begin{equation}\label{rat}
 R L_{xy}=\lambda^{-1} L_{(fx)(fy)}R\qquad (x,y\in T_\lambda).
\end{equation}
They hold for $P$ since $u$ restricts to $\lambda^{-1/2}f$ there. Together the equations define a rational linear space after scalar extension. Indeed choose eigenbases over a finite normal splitting field of $A$ and impose the equations on basis pairs within each eigenspace. Galois permutes the eigenspaces and preserves the entire system. The unique reduced row echelon form therefore has rational entries.

Every rational solution is Hodge. In the period eigenspace use $x=p,y=r$. The corresponding oriented orthonormal basis on the second side is $fp/\sqrt\lambda,fr/\sqrt\lambda$. Equation~\eqref{rat} intertwines precisely the two complex structures. Consequently $P$ is a real linear combination of rational Hodge maps on the weight-one spaces, hence of algebraic maps. The reversed equations give the same conclusion for $P^{-1}$.

Take rational nonisotropic $w\in T_1$. Equation~\eqref{inter} now makes $x\mapsto j_{uw}(ux)$ an algebraic tensor with real coefficients. Also $y\mapsto j_{uw}(y)$ is algebraic with real coefficients, by linearity in the last letter and the availability of all rational choices. Pair the two by trace on $M_2$. Polarizing the square relation gives
\[
       \Tr\big(j_{uw}(ux)j_{uw}(y)\big)
          =\dim(M_2)\,q_1(w)\,q_2(ux,y).
\]
Thus $u$ lies in the real span of algebraic maps by the projected diagonal on the second surface. So does $A^{1/2}$ by algebraicity of $A$ and polynomial interpolation at its real spectrum. Consequently $f=u A^{1/2}$ lies in the same span for correspondences between the surfaces. As $f$ is rational, rational linear algebra gives a rational cycle inducing $f$. Proposition~\ref{exact} supplies the last assertion.
\end{proof}

\subsection{The joint Hodge group}

\begin{proof}[Proof of Theorem~\ref{product}]
At a point on one of the curves the rational divisor part of $W$ is stable under $E$, since $E$ acts on $W$ by Hodge maps. Its perpendicular in $W$ is $T(S)$, also $E$-stable by self-adjointness. The action on the holomorphic line is through $\sigma$. The $E$-dimension of $T(S)$ is two or three since the distinguished real component contains a positive plane. Write $L=\End_{\Hdg}T(S)$. If $L$ is totally real, $\dim_L T(S)\ge3$ by Zarhin's theorem \cite{zarhin}. In $L$-dimension two the special orthogonal group would be a torus and its commutant would strictly contain $L$. Thus $L=E$ and $\dim_E T(S)=3$. If $L$ is CM then $E\subset L^+$, so $[L:E]$ is even. Necessarily $[L:E]=2$ and $\dim_L T(S)=1$. In particular every Picard jump on the indicated open is a rank-four CM case. In the totally real case the Hodge group is $\operatorname{Res}_{E/\Q}\SO(W)$ for the given ternary form. In the CM case it is the norm-one torus of $L/E$ restricted to $\Q$.

In K\"unneth tensors identify repeated rational Hodge-isomorphism types of $T$ using Lemma~\ref{pairmaps} in both directions. We claim that for the remaining pairwise nonisomorphic structures the joint Hodge group is the product. We give the argument on the twist $T(1)$.

The joint group is connected reductive and projects onto each factor. Its derived Lie algebra over $\C$ projects onto each simple ternary orthogonal Lie algebra. In a subdirect sum of simple Lie algebras, a simple ideal of the source maps either isomorphically or trivially to each factor, and two distinct ideals cannot both map onto the same one since their images commute. If one ideal accounts for two factors, the corresponding three-dimensional representations are isomorphic, being the adjoint representation of $\mathfrak{sl}_2$. The centre acts trivially there. The two factors cannot be in the same $T$ by surjectivity onto its full group. For different $T$ this gives a nonzero invariant in the complexified Hom space. Invariants of a rational algebraic group commute with scalar extension, so there would be a nonzero rational Hodge morphism, a contradiction. This proves independence of the semisimple factors, as in the reductions in \cite[\S6]{reduce}.

For the torus factors we use the character argument of \cite[Lemma~5.1]{torus} and \cite[Lemma~5.2]{rigid}. The remaining CM fields $L_j$ are pairwise nonisomorphic over $E$. Indeed an $E$-isomorphism can be composed with complex conjugation to match the holomorphic embeddings over $\sigma$, giving a Hodge isomorphism of the rank-one spaces. Take a common finite Galois closure $F/\Q$ in $\C$ using the holomorphic embeddings. In the geometric cocharacter space of the product of norm-one tori, tensored with $\Q$, let $v_j$ denote the difference of the holomorphic embedding and its conjugate in the $j$th factor. The Hodge cocharacter on the twist has torus projection $\sum_j v_j$ up to a common sign. The subgroup $\operatorname{Gal}(F/E)$ acts on each $v_j$ by the quadratic character for $L_j/E$. They are distinct, so character averaging isolates each $v_j$ in the span of the Galois translates of the sum. Translating also by an element inducing $\sigma'$ gives the other line in each torus. These vectors span all cocharacters over $\Q$. Thus the projection is the full product of the tori. The derived group maps trivially to the tori and the connected centre trivially to the semisimple factors. This proves the claim.

For a product group, tensor invariants factor by isomorphism type. Apply Theorem~\ref{big} on powers of each representative, use external products and undo the identifications by Lemma~\ref{pairmaps}. The remaining K\"unneth factors are algebraic. Finally the Mumford--Tate theorem for the joint system is supplied by Commelin \cite[Theorem~10.3 and Remark~10.4(iii)]{products}. The comparison and averaging argument of Proposition~\ref{transport} now gives rational Tate.
\end{proof}

\begin{corollary}\label{siblings}
Mark two surfaces on the paired curves for $W(a)$ and $eW(a)$ at the same oriented plane under the identity on the underlying $E$-vector space. The identification of the rank-six spaces, extended by zero on the source perpendicular, is induced by a rational codimension-two correspondence. At Picard number $16$ there is no nonzero rational Hodge similarity between the transcendental spaces. For two smooth projective families over the same smooth connected algebraic curve with this matching given by a global flat map, one relative correspondence suffices over the curve.
\end{corollary}
\begin{proof}
The identity preserves Hodge decompositions because multiplying by $e$ scales the form separately on the two real summands and preserves the oriented plane. It identifies the rational divisor parts and the transcendental parts. Indeed the divisor part of $W$ is an $E$-subspace, so its trace perpendicular agrees with its $E$-perpendicular for either form. Apply Lemma~\ref{pairmaps} to the transcendental map and use products of divisors for the remaining part. At rank six the common endomorphism field is $E$, so every nonzero Hodge map is the displayed identification times $b\in E^\times$. Its multiplier on the $E$-form is $eb^2$. By nondegeneracy of the trace pairing, a rational similarity would require $eb^2\in\Q^\times$. Its norm $2N_{E/\Q}(b)^2$ cannot be a rational square. For the relative claim apply Lemma~\ref{hilbert} and the multisection and trace argument of Theorem~\ref{curves} to the flat degree-four class.
\end{proof}

The norm obstruction already occurs at the level of the two parent forms in \cite[Theorem~4(b)]{pairref}. The corollary applies over the whole common period curve, whether or not a point is obtained by intersecting the original pencil. It does not give defining equations for the correspondence. Neither the embedding argument nor the mixed product theorem includes all ternary forms over $E$. For example the rank-six trace with Witt index one at $17$ in \cite[\S7]{long} cannot embed in either space in \eqref{ambient}. Both are split at $17$, so a six-dimensional subspace would intersect a totally isotropic four-space in dimension at least two.

\subsection{Uniform generators at a jump and over a field}

\begin{corollary}\label{generators}
Fix a finite list of surfaces as in Theorem~\ref{product}. On each surface take a point, a basis of divisor classes, and two rational classes spanning \eqref{cubic} on its cube. For each repeated isomorphism type of transcendental Hodge structure take identifications with a representative and their inverses as in Lemma~\ref{pairmaps}. These finitely many algebraic classes generate the Hodge classes on every product of powers of the list by linear combinations, external products, permutations and contractions by cup product. Units are understood.

For models over $K$ as in Theorem~\ref{product}, one finite Galois extension $K'/K$ suffices to define cycle representatives for all these generators. Their expressions as above span all potential Tate classes simultaneously for every prime $\ell$ and all powers. Over $K$ one may average the expressions over $\operatorname{Gal}(K'/K)$.
\end{corollary}

\begin{proof}
By the group calculation in Theorem~\ref{product} it suffices to treat one surface. Work first with complex coefficients, so that the two individual volume tensors $v_\nu\in\bigwedge^3 W_\nu$ are available. At rank six they give the two inverse pairing tensors by contracting two equal volumes in two slots, as in Proposition~\ref{return}. This gives the claimed generators there.

At rank four, let $0\ne h$ be a rational divisor in $W$. The divisor part of $W$ is the $E$-line $Eh$, negative definite after trace, and both projections $h_\nu$ are nonzero and nonisotropic. Orthogonality gives
\[
     W_\nu=T_\nu\perp \C h_\nu,\qquad
     0\ne\iota_{q_W(h,-)} v_\nu\in\bigwedge\nolimits^2 T_\nu .
\]
Contracting two copies of this binary volume in one position gives a nonzero multiple of the inverse form on $T_\nu$. The complex Hodge group on the two binary spaces is the product of their special orthogonal tori. Indeed the norm-one group of the CM extension acts on each by the two inverse characters. In isotropic bases $x_\nu,y_\nu$ of characters $1,-1$ for the corresponding $\mathbb G_m$, an invariant word has equally many $x_\nu$ and $y_\nu$ for each $\nu$. Each ordered pair $x_\nu\otimes y_\nu$ or $y_\nu\otimes x_\nu$ is a linear combination of the inverse form and binary volume. This gives every invariant by permutations and products. The span of the specified rational operations commutes with extension of scalars, proving the rational statement. In particular the relative cubics need no replacement at a CM point, though the divisor space grows.

Replace the finite set of cycle representatives in cohomology by cycles over $\bar K$ as in Proposition~\ref{transport} and take a common finite Galois field of definition. Diagonals and projections implementing the contractions are defined over $K$. Thus all expressions give classes fixed over $K'$ independently of the power or the prime. Conversely any class fixed after a finite extension is fixed by the connected algebraic monodromy group, hence is in the comparison span by the joint Mumford--Tate theorem. Averaging on this span is the ordinary projector to the invariants over $K$, realized on cycles by normalized trace. The field may depend on the chosen finite list.
\end{proof}

\section{Fields of definition and uniform representatives}\label{fields}

Here $K\subset\C$ is finitely generated, with algebraic closure $\bar K$ in $\C$. Consider a nonempty list $S_1,\ldots,S_k$ over $K$ as in Theorem~\ref{product}. Let $K_{\NS}$ be the field fixing the geometric divisor classes of the list. Write $n_6,n_4$ for the numbers of surfaces with $T$ of rational rank six and four, respectively, and $r_4$ for the number of distinct Hodge-isomorphism types among the rank-four spaces. Use the holomorphic embeddings to view the endomorphism fields $L_i$ inside $\bar K$. Choose indices $J$ consisting of all rank-four members except one representative per type. Write $w_i$ for the order of the roots of unity in $L_i$ for $i\in J$. Set
\[
             K_0=K_{\NS} L_1\cdots L_k .
\]
For earlier results on endomorphism fields and component groups see Elsenhans--Jahnel \cite[Theorems~4.5, 7.5, 7.7]{ej}. For the absolute determinant character see \cite[Theorem~4]{artin}. In the rank-six case we need the two-dimensional \emph{relative} determinant space.

\begin{theorem}\label{fieldbound}
There is a smallest extension $K_*/K$ inside $\bar K$ over which every rational Hodge class on all products of powers of the list has a cycle representative. It is finite Galois. If $K(3)$ is obtained by trivializing all $H^2_{\text{\rmfamily\'et}}(S_{i,\bar K},\Z/3(1))$, then
\[
 K_{\NS}\subseteq K_0\subseteq K_*\subseteq K(3),\qquad
 [K_0:K_{\NS}]\mid 2^{1+r_4},\qquad
 [K_*:K_0]\mid 2^{n_6}\prod_{i\in J} w_i.
\]
Here $w_i\in\{2,6,8\}$. For each $\ell$, $K_*$ is exactly the field cutting out the identity component of algebraic monodromy on the direct sum of the twisted second cohomologies. It suffices to test the actions on divisor classes, transcendental endomorphisms, rank-six cubics and one transcendental identification for each repetition of an isomorphism type.
\end{theorem}

\begin{proof}
The rational Hodge spaces have natural Galois actions. Indeed they consist of cycle classes over $\bar K$ by Theorem~\ref{product} and the Hilbert argument. Conjugation respects every Betti relation on these classes by comparison with one $\ell$-adic realization. It also respects the products, pairings, composition and adjoints. In each degree the action factors through a finite group, by choosing finitely many cycle representatives. A class fixed by a subgroup has a representative over its fixed field, by normalized trace from a finite extension. The common kernel on all the classes is normal and open by Corollary~\ref{generators}. This proves existence, minimality and the Galois assertion.

On each endomorphism field the Galois action is the ordinary one through its holomorphic embedding. Indeed an algebraic correspondence realizing an endomorphism acts on the one-dimensional space of algebraic two-forms by the same scalar, by de Rham comparison. That line has a basis over $K$, so conjugating the correspondence conjugates the scalar. These scalars distinguish the endomorphisms, since the holomorphic action is a unital map from a field. This proves the lower inclusions. Each $L_i$ contains the same $E$, and in rank four is quadratic over $E$. Isomorphic Hodge structures give the very same embedded field by conjugating with a Hodge identification. This proves the bound for $K_0$.

After fixing $K_0$, let $D$ be the rank-six cubic plane \eqref{cubic} for one of the rank-six surfaces. It is intrinsically the Hodge space in $T^{\otimes3}$, with twists understood. It is an $E$-line by action on one tensor slot. The induced Galois maps are $E$-linear of finite order, hence belong to $\{1,-1\}$ since $E$ is real. In particular the two determinant signs on the complex eigenspaces agree. For rank four the inverse metric and endomorphisms already generate the invariant tensors. Indeed over $\C$ the four field idempotents select the four ordered inverse-character pairs of the two binary spaces in the proof of Corollary~\ref{generators}.

For a further copy of a Hodge type take an identification $f:T_i\to T_j$ from a representative. Over $K_0$ write $g(f)=f b_g$. Then $g\mapsto b_g$ is a finite character into $L_i^\times$, since $g$ fixes the endomorphisms. In rank six its order divides two.
In rank four its order divides the corresponding $w_j$. The possible $w_j$ follow since $\varphi(w_j)$ divides four, $w_j$ is even, and the real quadratic subfield excludes primitive tenth and twelfth roots. If $\sqrt{-1}$ is in the field then so is $(1+\sqrt{-1})/\sqrt2$, of order eight. Thus four cannot be the full order. Order six is allowed in $\Q(\sqrt2,\sqrt{-3})$. Once these identifications are fixed, the cubics for further copies in rank six are transported from their representative, since they are the full Hodge space in the transcendental cube. Thus one sign per rank-six representative and one sign per further copy suffice in rank six. The product description of Theorem~\ref{product} proves the asserted divisibility. In particular $[K_*:K_0]\le 2^{n_6}8^{n_4-r_4}$.

For the connectedness assertion, the identity component fixes the indicated tensors by Mumford--Tate. Conversely consider a Galois element fixing all of them. It fixes the divisor spaces pointwise and preserves each transcendental cup form. In rank six the centralizer of $E$ among these isometries is the restriction of scalars of the orthogonal group of the ternary form, by nondegeneracy of the field trace. Fixing the cubics cuts this down to the special orthogonal group at both embeddings. In rank four centralizing $L_i$ leaves exactly the norm-one torus, since the space has $L_i$-dimension one and adjoint is complex conjugation. Finally the identifications force the diagonal actions on the repeated types. These are precisely the joint Hodge group conditions proved in Theorem~\ref{product}, valid also over $\Q_\ell$. Thus the common kernel is the inverse image of the identity component.

For the last inclusion take $\ell=3$. An element fixing the level acts as the identity modulo three on the tensor powers of the integral twisted second cohomologies, which are free by comparison. On the intersection of the $\Q_3$-span of the rational Hodge tensors with this lattice the same congruence holds by saturation. The action here has finite order. The principal congruence subgroup modulo three over $\Z_3$ is torsion free. Indeed for $I+3^d M$ with $d\ge1$ and some entry of $M$ a unit, cubing increases the depth $d$ by exactly one and taking a power prime to three leaves it unchanged, by the binomial formula. This proves $K_*\subseteq K(3)$.
\end{proof}

\begin{corollary}\label{norm}
For a surface of Picard number $16$ on either curve for $a$, suppose $E\not\subset K$. Then
\begin{equation}\label{normtest}
         N_{E/\Q}(a)\in\Q^{\times2}\ \cup\ 2\Q^{\times2}.
\end{equation}
Consequently if $-N_{E/\Q}(a)$ is square in $\Q_2$, every such model has $E\subset K$. This applies to both partners in the prime-indexed series of \cite[Theorem~1]{long}. In this case the cubic classes are defined over at most a quadratic extension of $K$, even before adjoining the divisor classes. The necessity of $E\subset K$ also holds over arbitrary subfields of $\C$ by descent of the model to a finitely generated subfield.
\end{corollary}

\begin{proof}
We apply the semilinear isometry calculation of \cite[Lemma~3.1 and Theorem~1(b)]{pairref} on the cubic plane itself. That paper uses a Galois-stable plane of extra divisors in a specified family. Here no such ambient surface over the field of definition is required.

Choose an $E$-basis of $T$ and let $\Delta$ be the determinant of its $E$-form. With the determinant pairing on $\bigwedge^3_\Q T$ the plane $D$ is the trace of $\langle\Delta\rangle_E$. Indeed over the splitting field take the two wedges of the projected basis vectors. They are conjugate and orthogonal, with the two conjugate determinants as norms. Multiplication by $E$ in a slot acts through the corresponding embeddings. The Galois action on $D$ preserves this pairing because it is induced by cup products, up to the rational normalization of alternation. If $E\not\subset K$, an element inducing the conjugation $\tau$ on $E$ acts as $z\mapsto b\tau(z)$ for some $b\in E^\times$, by the two-form argument in Theorem~\ref{fieldbound}. Thus
\[
             \Delta b^2=\tau(\Delta),\qquad
             (\Delta b)^2=N_{E/\Q}(\Delta).
\]
The elements of $\Q^\times\cap E^{\times2}$ form precisely the two square classes on the right of \eqref{normtest}. The determinants for the two signs are $-3/a$ and $-3e^3/a$ modulo $E^{\times2}$ by \eqref{pair}. Taking norms gives \eqref{normtest}. If $-N(a)$ is square at two, the norm has even valuation and negative-square unit class there. Neither permitted rational class has this property. The prime-indexed series satisfies the dyadic test by \cite[Proposition~13]{long}. Over a field containing $E$ the action on $D$ is by a single sign as above, independently of the action on divisors.
\end{proof}

\begin{corollary}\label{constant}
Suppose the family and base curve of Theorem~\ref{curves} are defined over $K$, the base is geometrically connected, and the period is nonconstant. The two relative cycles can be taken over a single Galois extension of the constants of degree dividing four. If $E\subset K$, the degree divides two. Both $E\subset K$ and the degree bound of two hold under the dyadic hypothesis of Corollary~\ref{norm}.
\end{corollary}
\begin{proof}
Choose an embedding of the function field $K(C)$ in $\C$ over $K$ giving a point of Picard number $16$. Such a point exists, since $K$ is countable and the nonconstant period on the curve avoids each rational hyperplane in $W$ off a discrete set in local charts. No nonzero rational vector of $W$ has zero projection at $\sigma$. The generic cubic plane has Galois image of order dividing four by the argument of Theorem~\ref{fieldbound} on $D$ alone. The image has order dividing two over $K(C)E$. Also $K(C)$ is regular over $K$, so Corollary~\ref{norm} gives the claim about $E$.

The geometric Galois group over $\bar K(C)$ acts trivially on this plane. Here is a cycle argument. Spread the two relative cycles over $\C$ obtained in Theorem~\ref{curves} to a smooth integral parameter variety over $\bar K$, shrinking to arrange flatness of their components over the parameters. Base change the parameter variety to $\C$. It stays connected and has both the given complex point and points from $\bar K$. On the total smooth ambient family the cycle classes restrict at any two such points to equal cohomology classes on the complex total space, by homotopy along a path. Flatness gives the fibre multiplicities. We therefore have two relative cycles over $\bar K$ with these same classes. Restricting them at the chosen transcendental point compares their generic classes with a basis of $D$, proving geometric triviality.

It follows that the action on $D$ factors through the constant Galois group. Over the extension killing this action, trace yields cycles on the generic cube. Take closures over the base curve. At the chosen point the two classes span $D$, hence by flatness they do so on every fibre. The assertion concerns these two classes. Additional divisors at special points can require other extensions.
\end{proof}

For instance in the paired setting of Corollary~\ref{siblings} there is also a restriction when $E\not\subset K$. If both models at Picard number $16$ are over such a $K$, the least field over which the specified transcendental identification $f$ has a cycle representative is cyclic quartic over $K$, with quadratic subfield $KE$. Indeed $f^\dagger f=e$ by the two trace forms. For $g$ inducing $\tau$ on $E$, write $g(f)=fb_g$. Then $b_g^2=\tau(e)/e=(s-1)^2$ and $b_g\tau(b_g)=-1$. Thus $g^2(f)=-f$. Over $KE$ only the two signs occur. An element fixing $f$ fixes $e$ and hence all $fE$, so the stabilizer is normal with cyclic quotient of order four. This is a conditional statement on the models, with no existence assertion for them.

\subsection{Other ternary curves over the same field}

For a ternary $E$-space $W$ of signatures $(2,1),(0,3)$ define $\Sigma(W)$ to consist of the finite primes at which its rational trace has Witt index one. Use the same period and family conventions as in Section~\ref{start}.

\begin{corollary}\label{more}
Theorems~\ref{curves}, \ref{product} and~\ref{fieldbound} and Corollaries~\ref{generators} and~\ref{constant} apply also to the curves with
\[
               \Sigma(W)=\varnothing,\quad\{2\}\quad\text{or}\quad\{3\},
\]
omitting the assertions specific to $a$. In the product, generator and field statements one can further include every Picard jump on any such ternary period curve over $E$, with no condition on $\Sigma(W)$.
\end{corollary}

\begin{proof}
For the singleton cases the local tests are those of \cite[Proposition~4.1]{census} and \cite[Corollary~3.4]{ridge}. Here are the details. Over $\Q_m$, $m=2,3$, the last four entries of $V_m$ in \eqref{ambient} form the unique anisotropic quaternary space \cite[Theorem~5.31]{sp}. For $m=2$ a sum of four squares with at least one unit cannot vanish modulo eight. For $m=3$ reduction modulo three forces the first two coordinates to be divisible by three, and division by three forces the other two. At all other finite primes this four-space is split. This follows at odd primes away from $m$ by unimodularity and square determinant, and for $V_3$ at two from $(-1,-1)_2(-3,-3)_2=-1$, the Hasse invariant of $\U^2$.

If $\Sigma(W)=\{m\}$, adjoining a plane to $q_W$ at $m$ therefore gives $V_m$. At every other finite prime write $q_W=\U^2\perp B$ and adjoin $-B$. The embedding at infinity follows by signature. Hence $V_m\perp(-q_W)$ splits off six hyperbolic planes everywhere locally. Repeated Hasse--Minkowski and Witt cancellation give $q_W\hookrightarrow V_m$. If $\Sigma(W)$ is empty the same local-global argument gives two hyperbolic planes in $q_W$. The remaining negative binary embeds in $\U\perp\langle-d\rangle$ for some positive integer $d$, by diagonalizing and rescaling the last basis vector. At a jump $T$ has signature $(2,2)$ by the proof of Theorem~\ref{product}. It always embeds in $\U^3\perp\langle-d\rangle$ for some $d$, using one vector in each hyperbolic plane and putting a negative vector last.

In these last two cases Floccari \cite[Theorem~5.11, \S3.1 and Remark~3.4]{fl} supplies both rational Hodge for powers and the algebraic tensor \eqref{standard} on $T$. In the singleton cases use Theorem~\ref{big} and Proposition~\ref{exact}. Lemma~\ref{pairmaps} therefore works also between these cases. All the group and generator calculations use only the common $E$, the stated signatures and these inputs. The relative argument uses the flat plane \eqref{cubic} and pointwise algebraicity on its curve. In particular at an isolated jump its two classes are algebraic by the assertion on powers there, even if the surrounding curve is outside the three cases.
\end{proof}

\subsection{A fixed bundle and a smooth representative}\label{jets}

We record a consequence for the order of quantifiers in the deformation problem. In a family as in Theorem~\ref{curves} or Corollary~\ref{more}, put $\cX=\cS^3_C$. Let $L$ be a relative product very ample line bundle and $H=c_1(L)$. Write $x$ for any flat rational section of the cubic plane \eqref{cubic}. Assume for the bundle statement that $H x=0$ on the fibres. This holds for a polarization perpendicular to $W$, in particular for a nonconstant period family. Indeed a relative divisor projects to a flat rational $(1,1)$-class in $W$, necessarily zero in that case.

\begin{theorem}\label{bundle}
There are integers $c,t>0$ and a finite Zariski open cover of $C$ such that on the relative cube over each open there is a \emph{single} rank-twelve vector bundle $V$ with trivial determinant and fibrewise Betti character
\[
                 \operatorname{ch}(V_b)=12+c x_b .
\]
It restricts compatibly to all full infinitesimal neighbourhoods of each fibre there. On the normalization of a rational curve of $L$-degree $d$ in that fibre all splitting degrees are between $-td$ and $td$. A single map to the Grassmannian of rank-twelve quotients of $\C^{18}$ on each open pulls the universal quotient back to $V\otimes L^t$, with Pl\"ucker line $L^{12t}$.

On the same opens there are smooth projective families of integral threefolds $Z_b\subset S_b^3$ with
\begin{equation}\label{smooth}
              [Z_b]=220t^3 H_b^3+2c x_b .
\end{equation}
This last assertion holds even without $Hx=0$. One can choose $x$ so that this one class, with points and divisors and the operations of Corollary~\ref{generators}, gives all Hodge classes on all powers of the fibre, including at jumps.
\end{theorem}

\begin{proof}
Take a cycle on the total space giving $x$ by Theorem~\ref{curves}. The rational Chern character gives a virtual class with the prescribed Chow class in codimension three and zero other components \cite{stacks}. For surjectivity, resolve each subvariety and push forward the structure sheaf. Riemann--Roch \cite[Theorem~15.2]{fulton} gives the required leading character, and one corrects the higher components in increasing codimension. Clear denominators and kill the torsion determinant by one more multiple. This gives $z\in K_0(\cX)$ of rank zero and trivial determinant with fibre character $cx$ for one $c>0$. Write $z=[F_+]-[F_-]$ with equal ranks $r\ge6$ by the resolution property and stabilization.

Use the rank argument of \cite[\S4]{scout}. Over an affine neighbourhood of a chosen point of $C$, take $a$ large and maps
\[
      \cO^{r+6}\to F_-\otimes L^a,\qquad
      \cO^{r-6}\to F_+\otimes L^a .
\]
They can be made a surjection and a subbundle injection on the chosen sixfold. Indeed the twists are generated there and rank failure has matrix codimension seven in either nonvacuous case. By properness these properties persist after shrinking. The sum $V$ of the kernel and cokernel has class $12[\cO]+[L^a]z$. Its determinant is trivial. Its first two Chern classes vanish rationally, and on a fibre $c_3(V_b)=2c x_b$. With $Hx=0$ the character is as claimed. In particular the central bundle is fixed before any jet order is prescribed. On deleting a codimension-two complete intersection from the central fibre and its thickenings, the restrictions of these lifts have zero loss of sections along the missing set. Their direct images under the open immersion are the original bundles by depth at least two on the Cohen--Macaulay thickenings, and their reduction maps onto the central bundle are surjective as sheaf maps.

Take a finite such cover. Uniformly for these finitely many bundles take $t$ large so that both $V\otimes L^t$ and $V^\vee\otimes L^t$ are relatively generated and formation of sections commutes with base change. Restriction to the normalization of a rational curve gives the two bounds. On a chosen fibre eighteen general sections of the first bundle generate by the same codimension-seven calculation. They extend and generate after shrinking about that fibre, giving the Grassmannian map.

Consider the first ten sections in this choice. On the fibre the rank-at-most-nine scheme is smooth of codimension three if nonempty. Indeed evaluation is submersive in the section variables, the rank-nine stratum is smooth of codimension three and the rank-at-most-eight locus has codimension eight in the matrix space. Apply generic smoothness to the incidence with the section parameters. To verify nonemptiness and connectedness, the kernel-line incidence on $S_b^3\times\PP^9$ is the zero scheme of a section of
\[
        (V_b\otimes L_b^t)\boxtimes\cO(1).
\]
It maps isomorphically onto the rank-drop scheme, as seen by inverting a nonzero nine-by-nine minor. Its fundamental class pushes forward to $c_3(V_b\otimes L_b^t)$ by the top Chern class formula, giving \eqref{smooth}. This class has positive degree against $H_b^3$ for $t$ large.

In the Koszul resolution of the incidence, the terms of exterior degrees $1$ through $9$ are acyclic by the projective factor. For $10\le j\le12$ the factor $\bigwedge^j V_b^\vee\otimes L_b^{-tj}$ has no cohomology below degree six by duality and Serre vanishing, uniformly by relative vanishing and base change. The corresponding terms start in total degree $6+9-j\ge3$. Thus $H^0(\cO_{Z_b})=\C$, giving integrality by smoothness. The choice works over a neighbourhood by properness and openness of transversality, and a finite subcover suffices. If desired, subtract a smooth complete intersection of degrees $4t,5t,11t$ in $H_b$ to represent $2c x_b$.

Finally choose an $E$-basis volume in $\bigwedge^3_E W$ and write $\Delta$ for its determinant norm. In split coordinates let $x$ have components the volumes times the conjugate values of $z_0\in E^\times$. Choose $\Delta z_0^2\notin\Q$, possible since the squares in $E$ span $E$ over $\Q$. Contracting two copies of $x$ in two slots and lowering one remaining index gives, up to a common nonzero rational factor, the operator with eigenvalues $\nu(\Delta z_0^2)$ on the two blocks and zero outside $W$. This follows by the cofactor formula. Applying it to one slot of $x$ gives an independent rational cubic. The calculation is on the flat space $W$, so it survives every jump. Use Corollary~\ref{generators}. The argument gives no numerical bound on the twists or denominator.
\end{proof}

\section{Products with Kuga--Satake factors}\label{abelian}

We give a mixed version of the passage to the abelian variety in \cite[Theorem~3.5]{fl}. For the individual isogeny and the change of polarization in rank six see \cite[Lemma~4.1, Proposition~4.2 and Corollary~4.3]{rescale}. The distinction between the abelian variety and its correspondence matters here.

\begin{theorem}\label{ksmixed}
The rational Hodge and Tate conclusions for products in Theorem~\ref{product} and Corollary~\ref{more} continue to hold after adjoining arbitrary powers of the Kuga--Satake varieties of the listed surfaces. We may also add the Kuga--Satake varieties of \emph{any} projective K3 surfaces with a real quadratic field acting by Hodge endomorphisms on $T$ of dimension three over that field. These quadratic fields may vary. In the second assertion we add only the abelian varieties. Abelian isogeny factors are allowed throughout. The field bounds of Theorem~\ref{fieldbound} concern the K3 products alone.
\end{theorem}

\begin{proof}
First treat a list of K3 surfaces with algebraic \eqref{standard} and their associated abelian varieties, using the transcendental convention of Section~\ref{mixed}. We require the group calculation of Theorem~\ref{product} and Hodge on powers of each member. In that calculation the real ternary cases can have different real quadratic fields. The only use of a common field in the independence proof is for the CM tori. Repeated $T$-types are identified by Lemma~\ref{pairmaps}. For them the $M$ are isomorphic by \cite[Proposition~4.2(a)]{rescale}. Indeed the rational space in \eqref{rat} has an invertible real point and hence an invertible rational point by density. This proof of the isogeny uses no algebraicity assumption on \eqref{standard}. The resulting weight-one identifications and their inverses are algebraic.

Keep one representative per type. For each, the algebra of operators on $M$ generated by the right multiplications and the $j_w(x)$ for varying $x$ is the full endomorphism algebra. To see this in a rational orthogonal basis, conjugation by a basis letter $v$ is $j_w(v)$ followed by right multiplication by $w^{-1}v^{-1}$. It acts on even basis monomials by the sign recording whether $v$ occurs. The joint sign projections thus give each individual coordinate projector. Right multiplications take each basis monomial to every other, giving the matrix units.

Let $G_i$ be the Hodge group on $T_i(1)\oplus M_i$, meaning the smallest rational algebraic subgroup containing the Hodge circle. Its projection onto the Hodge group on $T_i(1)$ has finite kernel. An element in the kernel centralizes all the displayed operators because the right action and $j_w$ are Hodge tensors. It thus acts by a scalar on $M_i$, necessarily a sign by the polarization. Both signs occur by the value at $-1$ of the Hodge circle. The joint Hodge group projects onto the product on the $T_i(1)$, by independence. As a closed subgroup of $\prod_i G_i$ it therefore has full dimension, hence is the whole product by connectedness. In particular every invariant tensor uses an even number of $M_i$ slots separately for each type.

Pair those slots using the polarizations to regard each pair as a twisted endomorphism space. The matrix-unit calculation gives a surjection onto $\End(M_i)$ from a finite sum of tensor powers of $T_i(1)$, including the unit. Use the multilinear words in $j_w$ with fixed rational right multiplications, retaining enough words to span. The maps are algebraic tensors. The use of basis letters proved surjectivity, without requiring them to be algebraic classes. Every rational Hodge tensor in the target lifts to a rational Hodge tensor by polarizability. Theorem~\ref{product} and its group proof supply all the lifted classes by cycles. This proves rational Hodge since exterior powers of weight one give the abelian cohomology by cup product.

For the arithmetic assertion first work over a finitely generated common field for all these objects. Consider the group on the $T_i(1)$, the $M_i$ and the Tate line required to project on the first and last spaces into their joint Mumford--Tate group, to preserve the tensors $j_w$ and the right multiplications and to respect the polarizations with the indicated Tate twists. Its kernel on the first and last spaces is finite by the matrix-unit calculation. Both the joint Mumford--Tate group and the connected $\ell$-adic group are contained in this group after comparison. For the latter use algebraicity of the tensors and the K3 Mumford--Tate theorem for the projection \cite[Theorem~10.3 and Remark~10.4(iii)]{products}. Both project onto the prescribed group on the first and last spaces. Thus both equal the identity component by dimension. This gives rational Tate by the same descent as in Proposition~\ref{transport}.

Finally consider a further ternary case over a real quadratic $F$, with rational trace pairing $q$ of the $F$-form $\phi$. This description follows by trace duality and self-adjointness. We recall why its Hodge structure admits another polarization $\Tr_{F/\Q}(\lambda\phi)$ of Witt index two \cite[Lemma~4.1]{rescale}. Only finitely many finite places have $\phi$ anisotropic, by reduction of a unimodular ternary at odd places. At each rational prime $p$ below them choose a local multiplier so that
\[
          -\det(q)N_{F/\Q}(\lambda)\notin\Q_p^{\times2}.
\]
The local norm subgroup has index at most two in a group with at least four square classes. Indeed scalar multiples of the binary norm form have fixed determinant class, hence at most two isometry types by local classification \cite[Theorem~7.32]{sp}. Two multiples are isometric precisely when their ratio is a norm, by evaluating at $1$ in one direction and multiplying by a field element in the other. In the split case the norm is surjective. Weak approximation gives one totally positive $\lambda$ satisfying these conditions. This expression is the signed determinant modulo squares. At the indicated primes it rules out local index one by the determinant of the anisotropic quaternary. At the others the $F$-isotropic lines give two rational isotropic dimensions locally. Hasse--Minkowski gives two rational planes.

Realize the resulting polarized Hodge structure as the transcendental space of another projective K3. Indeed it embeds in $\Lambda_\Q$ by splitting six planes off the difference by Meyer, and one applies the period theorem. No new rational $(1,1)$ vector occurs in the re-polarized space. The perpendicular has signature $(1,15)$, so a positive integral class gives projectivity \cite[Chapter~17, Proposition~1.3]{huy}. Floccari \cite[Theorem~5.11]{fl} applies as in Corollary~\ref{more}. Its abelian variety is isogenous to the requested one by the isogeny argument above. This proves the additional assertion. The primitive-cohomology convention for Kuga--Satake gives an isogenous power \cite[Remark~3.4]{fl}. Splittings up to isogeny act by algebraic maps.

For Tate we can adjoin all auxiliary models and isogenies to the original field, still within a finitely generated subfield of $\C$. Any original invariant remains invariant there and so lies in the comparison span of complex cycle classes. Specialize those cycles on the fixed product to the original algebraic closure by the Hilbert argument and average as before. This last step does not require the auxiliary field to be a finite extension.
\end{proof}

In particular the extra abelian assertion includes the example at $17$ in \cite[\S7]{long}. The rational isogeny of the two weight-one spaces does not supply a cycle inducing the change of polarization on the K3 surfaces themselves.

\section{Mixed products after good reduction}\label{reduction}

The result in this section is independent of the two geometric constructions. Fix any real quadratic field $E_0$. Consider projective K3 surfaces $S$ over number fields such that for a complex embedding
\[
         E_0\subseteq\End_{\Hdg}T(S),\qquad m=\dim_{E_0}T(S)\in\{2,3\}.
\]
Take good reductions, meaning K3 special fibres of smooth projective models at finite places. We allow extension to a common finite field $k$ of characteristic $p$ and forms that become such reductions after a finite extension of $k$. In particular for $E_0=E$ we allow number-field members on every ternary curve of the indicated signatures, with unrestricted $\Sigma(W)$, including the example obstructed at $17$ in \cite[\S7]{long}. Only the condition on $T(S)$ is used.

\par
\begin{theorem}\label{finite}
Let $Y_1,\ldots,Y_j$ over $k$ be any such reductions or forms for the same $E_0$. Their geometric Picard numbers are $18$ or $22$. In the former case the height is one if $p$ splits in $E_0$ and two otherwise.

Over a common finite extension of $k$, all potential Tate classes for all products of powers of the list are generated by points, divisors and codimension-two correspondences between pairs, including self-pairs. Over $k$ and every finite extension, rational Tate holds for all these products, for all $\ell\ne p$ and in rational crystalline cohomology.
\end{theorem}

For surfaces over $\Q$ at odd good primes, Elsenhans and Jahnel \cite[Theorem~4.9 and Corollaries~4.11--4.13]{ejrank} give the Frobenius alternatives, the Picard congruence modulo four and nonordinarity at inert primes. For $m=3$ and $p\ge5$, Charles \cite[Theorem~1(2)]{charles} gives the lower bound $18$. For the CM case $m=2$ see K.~Ito \cite[Theorem~1.1]{ito}. For individual powers see \cite[Propositions~5.3 and 5.7]{lift} and the wider range in \cite[Corollary~5.3]{li}. For mixed products compare Pineda Montoya \cite[Corollaries~3.4 and 3.8, Appendix~D]{finiteprior}. His transfer uses full Tate for abelian varieties. We use the isogeny theorem on the abelian side. The common real quadratic field controls relations across the list, while lifts preserving Picard rank will give the relevant Kuga--Satake tensors.

\subsection{The spectra and their relations}

Take a finite extension fixing the divisor classes of all the reductions and of the characteristic-zero models, making the indicated identifications, and making the group generated by all normalized K3 Frobenius eigenvalues torsion free. For the generic divisor classes we may first extend the number fields at the chosen places. The eigenvalue group is finitely generated, so a common power kills its torsion. Write $Q$ for the resulting size of the finite field. We can enlarge the field and update $Q$ at any later step. Potential Tate classes are those fixed after some finite extension, using the usual Tate twist.

For one reduction $Y$ and $\ell\ne p$, let $U_\ell$ denote the orthogonal complement of the specialized generic divisors in $H^2_{\text{\rmfamily\'et}}(Y_{\bar k},\Q_\ell(1))$. It has dimension $2m$ by smooth proper base change. The geometric Frobenius $F$ on it is semisimple \cite[Corollaire~1.10]{delk}, \cite[proof of Lemma~10.4]{iik}. Its characteristic polynomial is rational and independent of $\ell$, by the zeta function and subtraction of the fixed generic part. By Mumford--Tate on the characteristic-zero K3 surface \cite[Theorem~1.1]{commelin}, some power of $F$ commutes with $E_0\otimes\Q_\ell$ on $U_\ell$, using comparison at the chosen complex embedding. Indeed the connected monodromy group centralizes these Hodge endomorphisms. Distinct eigenvalues remain distinct under every power, so $F$ itself commutes with this action. This avoids any need to choose connectedness fields uniformly in $\ell$.

The action of $E_0$ is self-adjoint by Zarhin's theorem. Over $\overline{\Q}_\ell$ the two orthogonal blocks are nondegenerate of dimension $m$, with determinant of Frobenius one since $-1$ is excluded. Their normalized polynomials are
\begin{equation}\label{polys}
          (X-1)^{m-2}(X^2-c_\nu X+1),\qquad
           \{c_\nu\}=\{\nu(c):\nu:E_0\hookrightarrow\overline{\Q}\}
\end{equation}
as an unordered pair with multiplicity, for some $c\in E_0$. To see the assertion about $c$, remove the indicated powers of $X-1$ and compare coefficients. The sum and product of the two traces $c_\nu$ are rational and independent of $\ell$. Two distinct rational traces are impossible, since at an inert prime $\ell\ne p$ the local Galois group interchanges the blocks. If the traces generate a quadratic field, every split prime $\ell\ne p$ of $E_0$ has both traces in $\Q_\ell$, so that quadratic field must be $E_0$. Indeed for two different quadratic fields there are infinitely many primes split in one and inert in the other by Chebotarev.

If one quadratic has root $1$, both do. The divisor Tate theorem \cite[Theorem~1.5 and Remark~1.6]{iik} now gives either geometric rank $22$ or $18$. In the latter case exactly four roots are nontrivial. They have absolute value one at every complex place and are units away from $p$, by the Weil theorem and reciprocity of the roots. For any such root $\alpha$, $L=E_0(\alpha)$ is a totally imaginary quadratic extension of $E_0$, with conjugation sending $\alpha$ to $\alpha^{-1}$. Indeed its trace over the reciprocal pair belongs to $E_0$, and neither real value $1,-1$ is possible. We use the K3 slope formula \cite[\S6.3, Proposition~6.6 and proof of Lemma~6.8, Lemma~10.6]{iik}, \cite[Proposition~2.4, Definition~2.5 and the paragraph after Remark~2.6]{lift}. In finite height $h$ the normalized slopes are $-1/h,0,1/h$, with multiplicity $h$ for each nonzero slope. Infinite height forces all slopes zero and all roots to be torsion by Kronecker's theorem. Thus in rank $18$ we have finite height $h\le2$.

If $p$ has just one prime in $E_0$, a nontrivial root has a nonzero valuation above it by Kronecker's theorem. The prime must split in $L/E_0$ because conjugation negates the valuation. Both valuations above it are nonzero, and the same applies to every nontrivial root. Thus $h=2$.

Suppose $p$ splits in $E_0$. Apply the same characteristic-zero Mumford--Tate theorem at $\ell=p$ and pass to a finite number-field extension on which the action centralizes $E_0\otimes\Q_p$ and fixes the divisors. On restriction to the decomposition group the twisted degree-two representation is crystalline by good reduction \cite[Theorem~1.1(i)]{bms}. It is the orthogonal sum of a trivial divisor part and two nondegenerate $m$-dimensional blocks for $E_0\otimes\Q_p=\Q_p^2$. Taking crystalline periods preserves this decomposition and the pairings, by tensor compatibility on crystalline representations. This gives summands stable under \emph{semilinear} Frobenius on the isocrystal of the special fibre. In each block the negative-slope part is totally isotropic by the pairing, so has dimension at most one. A nonzero such part has integral slope, since in rank one Frobenius is a scalar over an unramified field times Witt Frobenius. Hence $-1/h$ is integral, giving $h=1$.

In this split case each nontrivial root has nonzero valuation above exactly one of the two primes of $E_0$. Indeed at a fixed place above $p$ only one reciprocal pair is nonunit. The two traces are thus distinct, and a lift of the interchange of the primes of $E_0$ interchanges the pairs. All conjugates of a given root over $E_0$ equal that root or its inverse. Thus the property of being a unit is constant over each fixed prime of $E_0$, and interchanging the primes exchanges the nonunit and unit pairs.

We claim that, across the entire list, the distinct nontrivial roots up to inversion are multiplicatively independent. Take a finite Galois field $D/\Q$ containing all the roots and $E_0$. In $D^\times\otimes_\Z\Q$ each root spans the character of $\operatorname{Gal}(D/E_0)$ corresponding to its quadratic extension $L/E_0$. Distinct characters separate by averaging, so only roots belonging to the same $L$ need comparison. Each has valuations supported at one conjugate pair of primes of $L$, by the preceding paragraphs. With the normalization $v(Q)=1$ the two values are $\pm1/h$ with the same $h$ throughout the list of nonsupersingular surfaces. Thus two such roots with the same support are equal or inverse modulo a root of unity by Kronecker. The torsion-free choice of field removes this ambiguity. Different supports for the same $L$ are disjoint, proving independence by taking valuations.

\subsection{A lift and the rank-four Clifford algebra}

For a reduction of geometric Picard number $18$ write $R_\ell$ for the orthogonal complement of \emph{all} geometric divisors in the twisted degree-two space. It is the four-dimensional sum of the nontrivial eigenspaces. Its projector is algebraic by the inverse intersection matrix and the point projectors. We use a new lift of the surface, which need have no relation to the original number-field member.

By Ito, Ito and Koshikawa \cite[Theorem~2.8, Corollary~2.9 and \S3.1]{lift}, the endomorphisms of the transcendental numerical motive form a central division algebra over the field $Z$ generated by normalized Frobenius. Its degree over $Z$ is $4/[Z:\Q]$. The field $Z$ is CM of degree two or four by the reciprocal roots, and adjoint induces complex conjugation there. There is an adjoint-stable maximal subfield. In degree one over the centre this is immediate. Otherwise there is a noncentral self-adjoint element. Indeed every element is a sum of a self-adjoint element and a nonzero purely imaginary central scalar times another self-adjoint element, by taking symmetric and skew parts. A noncentral self-adjoint element generates a quadratic field over $Z$ by its reduced characteristic polynomial and the division property. This is a maximal subfield stable under adjoint.

Thus \cite[Theorem~3.10]{lift} gives, after finite extension, a projective K3 lift over the integers of a finite extension $B$ of $\Q_p$ preserving the geometric Picard rank. Fix an abstract embedding $B\hookrightarrow\C$, possible by transcendence degree. The lift has transcendental space $T$ of signature $(2,2)$. As in Corollary~\ref{more} it embeds in $\U^3\perp\langle-d\rangle$, so Floccari \cite[Theorem~5.11 and Remark~3.4]{fl} gives \eqref{standard} with $M=C^+(T)$ of dimension eight.

Here are details of specialization, following \cite[\S4.3 and Lemma~4.4]{li} with a change for even rank. Spread the abelian variety, a polarization, right multiplications by a rational basis of $C^+(T)$ and the cycle for $j_w$ for one rational nonisotropic $w$ over a smooth integral base of finite type over $\bar B\subset\C$, keeping the lifted surface constant. Right multiplications are weight-one Hodge maps, hence homomorphisms up to isogeny. Clear denominators and shrink the base. At a closed point all the data are defined over a finite extension of $B$, and the required identities still hold. Indeed the original complex point and the chosen point can be joined by a path after complex base change. Smooth proper cohomology is a local system and the cycle actions are flat. We retain an identification of the transported weight-one space with the regular even module, its right action and the formula for $j_w$. Use as alternating pairing the one from cup product with the appropriate power of the abelian polarization. Comparison gives the identities for every $\ell\ne p$.

We use the following centralizer calculation over any characteristic-zero coefficient field. An invertible operator on $C^+(T)$ commuting with all right multiplications is left multiplication by some $z\in C^+(T)$. If it also commutes with all $j_w(x)$, applying the equality to $1$ gives $zxw=xzw$. Thus $z$ commutes with every vector since $w$ is invertible. Only scalars in the even part do so. In an orthogonal basis conjugation by a letter negates precisely the even monomials containing that letter. It is important here to commute with $j_w(x)$ itself, since the even algebra can have larger centre.

At the good place inertia acts trivially on the lifted surface cohomology and on the prime-to-$p$ twist. By the calculation it acts by scalars on abelian $H^1$, hence by signs by the polarization. The N\'eron--Ogg--Shafarevich criterion \cite[Theorem~1]{st} gives good reduction of the abelian variety after finite extension. Specialize the cycles by closure and fibre intersection. The maps specialize by smooth proper base change and compatibility of cycle classes with specialization. Since the lift preserves Picard rank, the lifted $T(1)$ realizes precisely $R_\ell$. We can take a common finite field extension with all these data. In particular on $M_\ell=H^1_{\text{\rmfamily\'et}}(A_{\bar k},\Q_\ell)$ of the reduced abelian variety the geometric Frobenius $G$ commutes with the right action, and for normalized Frobenius $F$ on $R_\ell$ we have
\begin{equation}\label{finitej}
            G j_w(x)G^{-1}=j_w(Fx).
\end{equation}
Right multiplication gives the same identity for all last letters. The tensors are algebraic, with changes of coefficients allowed. For different residue fields all the conclusions refer to the resulting common extension, with the polynomials in \eqref{polys} computed anew.

\subsection{Correspondences between reductions with a common root}

Suppose two nonsupersingular members share a nontrivial root. They have the same entire normalized polynomial on $R_\ell$, since the root determines $c_\nu$ in \eqref{polys} and hence the unordered pair of traces. Over $\overline{\Q}_\ell$ there is a Frobenius-equivariant isometry $u:R_{1,\ell}\to R_{2,\ell}$ after extending scalars. Indeed choose arbitrary isomorphisms on one space of each reciprocal pair, with the inverse dual maps on their partners. We show that every such isometry is algebraic in this realization.

Write $P=C^+(u)$ in the transported regular modules. It identifies the right multiplication algebras and carries $j_w(x)$ to $j_{uw}(ux)$ by conjugation. Hence $P G_1 P^{-1}$ and $G_2$ commute with the same right multiplications and act identically by conjugation on every $j_{uw}(y)$ by \eqref{finitej}. Their ratio is scalar by the centralizer calculation, which works also for the nonisotropic last letter $uw$ over the extended coefficient field. Both determinants equal $Q^4$ since the weight-one spaces are of dimension eight with alternating polarization of multiplier $Q$. The eighth power of the scalar is therefore one. A common extension of degree eight makes $P$ and $P^{-1}$ Frobenius equivariant for every such isometry. They are then algebraic with $\overline{\Q}_\ell$ coefficients by Tate's homomorphism theorem \cite[Main Theorem, p.~134]{tate}, by duality from Tate modules and extension of scalars. Pairing $P j_w(x)P^{-1}$ with $j_{uw}(y)$ by trace gives
\[
                  8\,q_1(w)\,q_2(ux,y)
\]
as in Lemma~\ref{pairmaps}. These contractions use the specialized polarizations, cup product and proper projections. In particular the conversion of the two weight-one tensor legs to a map uses cup product with a power of the abelian polarization. We obtain an algebraic correspondence on the two surfaces inducing $u$ on the projected spaces.

All maps between matching nontrivial eigenspaces are now available. The spectral projections are polynomials in the normalized Frobenius on the summand. Its action on twisted degree two is realized by pullback along the $Q$-power Frobenius divided by $Q$, using its graph and the projector. Inseparability causes no problem for this rational correspondence. Project an isometry to one such block. The result can be any invertible matrix between the two spaces, and invertible matrices span the full matrix space. The same argument works on a self-pair. Thus all inverse-eigenvalue tensor pairs are algebraic by duality, including in the presence of multiplicities. Trace down the cycles if auxiliary extensions were used, since their projected classes are fixed over the chosen field.

\begin{proof}[Completion of the proof of Theorem~\ref{finite}]
By multiplicative independence every invariant eigenword consists of fixed letters and matched inverse pairs, up to permutation. The former are algebraic by divisor Tate and the point and unit classes, using closed points divided by their degrees. The latter were just constructed. Extending the coefficient field is faithful on vector spaces, so rational cycles span the required space over $\Q_\ell$. Choose bases from rational cycles for the one-factor and two-factor invariants first. Their products and permutations span in every power. No further extension enlarges these spaces by the torsion-free choice of field. Over any smaller finite field of definition one takes the normalized trace of the expressions, using a common overfield if necessary.

For clarity the same generators work in crystalline cohomology. On a product of dimension $d$ over a field of size $p^a$, take bases from rational cycle expressions for the prime-to-$p$ invariants in degrees $2r,2d-2r$ with twists $r,d-r$. The intersection matrix is nonsingular by semisimplicity and Poincar\'e duality. The same matrix proves independence in rational crystalline cohomology. The dimension of the $\varphi^a=p^{ar}$ space over the fraction field of the Witt vectors is at most the corresponding algebraic multiplicity, equal to the prime-to-$p$ fixed dimension by compatibility of characteristic polynomials and K\"unneth. On that space $p^{-r}\varphi$ defines a semilinear action of the cyclic Galois group over $\Q_p$. Its fixed dimension over $\Q_p$ equals the dimension before descent. Thus the cycles span the $\varphi=p^r$ classes. This is the argument of \cite[Lemma~10.4]{iik} and \cite[Lemma~3.1]{finiteprior}. It also shows that one can take the same rational cycle bases at every coefficient prime.
\end{proof}

\paragraph{Verification and acknowledgments.}
The accompanying \texttt{anc/check.py} tests the two rational isometries, the finite sign and intersection calculations, and examples of the exterior traces, Clifford operators, cubic contractions and field calculations. Run it with Python 3.10 or later and assertions enabled. These finite checks do not verify the global geometry. I thank Roy van Rijn for suggesting the original question about determinants on K3 powers. I used OpenAI Codex (GPT-6) extensively to develop the mathematics, write the paper, check sources and perform the calculations. Separate AI agents examined the arguments, and I used their reports in revising the text. No human verification, external peer review or formal proof is claimed.

\clearpage
\begingroup\small\raggedright

\endgroup
\end{document}